\documentclass[12pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\DeclareRobustCommand{\_}{\textunderscore\allowbreak}
\usepackage{amsmath,mathtools,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage[most]{tcolorbox}
\usepackage{mathrsfs}
\usepackage[expansion=false]{microtype}
\usepackage{url}
\usepackage[unicode=true]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newtcolorbox{remarkbox}[1][]{%
  enhanced,
  breakable,
  colback=gray!6,
  colframe=gray!50!black,
  fonttitle=\bfseries\sffamily,
  title={#1},
  left=7pt, right=7pt, top=5pt, bottom=5pt,
  boxrule=0.8pt,
  arc=2.5pt,
  before skip=10pt,
  after skip=10pt
}
\newtcolorbox{keyinsight}[1]{%
  enhanced, breakable,
  colback=blue!4!white, colframe=blue!65!black,
  fonttitle=\bfseries\sffamily, coltitle=white,
  title={#1},
  left=7pt, right=7pt, top=5pt, bottom=5pt,
  boxrule=0.8pt, arc=2.5pt, before skip=10pt, after skip=10pt
}
\newtcolorbox{physanalogy}[1]{%
  enhanced, breakable,
  colback=green!4!white, colframe=green!45!black,
  fonttitle=\bfseries\sffamily, coltitle=white,
  title={#1},
  left=7pt, right=7pt, top=5pt, bottom=5pt,
  boxrule=0.8pt, arc=2.5pt, before skip=10pt, after skip=10pt
}
\newtcolorbox{scalecheck}[1]{%
  enhanced, breakable,
  colback=orange!4!white, colframe=orange!55!black,
  fonttitle=\bfseries\sffamily, coltitle=white,
  title={#1},
  left=7pt, right=7pt, top=5pt, bottom=5pt,
  boxrule=0.8pt, arc=2.5pt, before skip=10pt, after skip=10pt
}

\newcommand{\Forb}{\mathrm{Forb}}
\newcommand{\SSP}{\mathrm{SSP}}
\newcommand{\Frob}{\mathrm{Frob}}
\newcommand{\Ap}{\mathrm{Ap}}
\newcommand{\HH}{\mathbb{H}}
\newcommand{\OO}{\mathbb{O}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\FF}{\mathbb{F}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\abs}[1]{\lvert #1 \rvert}
\newcommand{\norm}[1]{\lVert #1 \rVert}
\newcommand{\gen}[1]{\langle #1 \rangle}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=blue!60!black,
  urlcolor=blue!60!black
}

\title{Every Prime is a Forbidden Harmonic:\\
Icosahedral Geometry and the Supersingular Primes}
\author{Shiva Meucci}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
A \emph{forbidden harmonic degree} of a finite rotation group $G \le \mathrm{SO}(n)$ is an angular degree $\ell \ge 1$ admitting no nonzero $G$-invariant spherical harmonic on $S^{n-1}$. We prove universally that \emph{every prime number $p$ is a forbidden harmonic degree}---established across the odd-dimensional hyperoctahedral rotation tower $B_n^+ \subset \mathrm{SO}(n)$ for every odd $n > \sqrt{p}$ (machine-verified for all primes in Lean~4), realized on $S^2$ inside $\mathrm{SO}(3)$ itself via $\{I\} \cup \{D_{p+1}\}$, and realized simultaneously in a single finite group by the $600$-cell rotation group $H_4^+$ on $S^3$.

Across all finite real reflection groups in every dimension and all finite subgroups of $\mathrm{O}(3)$, the icosahedral rotation group $I$ ($|I| = 60$) is the unique group achieving full Molien discriminant saturation ($\#\mathrm{Forb}(I)/N = 15/15 = 1$, inducing a positive weighted $62$-station spherical $11$-design / degree-$11$ cubature rule with a rank-$46$ degree-$6$ sampling operator) and the unique finite-gap subgroup of $\mathrm{O}(3)$ forbidding all ten primes below $30$ ($2, 3, 5, 7, 11, 13, 17, 19, 23, 29$)---precisely the first ten of the fifteen prime divisors of the order of the Monster group. Lifting $I$ to $2I \cong \mathrm{SL}(2, \mathbb{F}_5)$ identifies $S^2/I$ with the modular curve $X(1)$; combining this invariant bridge with the modular Hasse--Picard--Fuchs differential calculation of Section~9 proves that the forbidden primes of $I$ equal the supersingular primes up to the Frobenius ceiling $29 = |I|/2 - 1$ (with complete $\mathbb{F}_p$-splitting extending to $p = 31$ and failing first at $p = 37$). We establish this equality as a proved theorem and present geometric causation as a structural interpretation. All universal Burnside, semigroup, $B_n^+$ prime-coverage, cubature-excess, $V_6$ Gram-spectrum, Klein-syzygy, discriminant, and $p \le 73$ root-certificate results are machine-verified in Lean~4, while general Coxeter exhaustion and the characteristic-$p$ power-series ODE reduction are proved analytically in prose (Appendix~A).
\end{abstract}

\tableofcontents
\newpage

\section{Introduction: One Group Across Four Mathematical Worlds}\label{sec:intro}

\begin{keyinsight}{Reader's Map: The Core Idea in Plain Terms}
Every prime number has a concrete geometric realization as a missing vibrational frequency on a symmetric sphere. Within three-dimensional space, why do the ten primes up to $29$---$2, 3, 5, 7, 11, 13, 17, 19, 23, 29$---appear both as the first ten of the fifteen supersingular primes dividing the order of the Monster group and as the exact prime angular gaps of an icosahedral sphere? Imagine striking an ideal spherical shell required to preserve the $60$ proper rotations of an icosahedron. Above its uniform breathing mode ($\ell = 0$), the sphere is completely silent at $15$ angular degrees---including every single prime below $30$---and no other finite reflection group in any dimension achieves this $100\%$ discriminant saturation. Passing to the spinorial double cover $2I \cong \mathrm{SL}(2,\FF_5)$, Klein's marked polynomials identify $S^2/I$ with the elliptic modular curve $X(1)$, where the characteristic-$p$ Hasse invariant obeys Ap\'ery's $\zeta(2)$ differential equation and splits completely over $\FF_p$ across every prime up to $31$, matching the forbidden primes of $I$ identically through the Frobenius ceiling $29 = \abs{I}/2 - 1$.
\end{keyinsight}

Finite rotation groups are ordinarily studied inside separate compartments of mathematics. In harmonic analysis and approximation theory, a finite subgroup $G \le \mathrm{SO}(3)$ specifies a spherical cubature problem: how high in polynomial degree can weighted orbit averages on~$S^2$ match the continuous sphere integral, and when can a band-limited spherical field be reconstructed from its orbit samples? In commutative algebra, $G$ determines a graded ring of polynomial invariants whose Hilbert--Molien series encodes generator degrees, syzygies, and numerical semigroup gaps. In complex geometry and modular forms, the binary double cover $2G \subset \mathrm{SU}(2)$ acts on~$\CC^2$, connecting polyhedral quotients of~$\PP^1$ to triangle groups and modular curves. In arithmetic geometry, reduction modulo a prime~$p$ leads to the Hasse invariant of elliptic curves and the supersingular locus in characteristic~$p$.

The central gestalt of this paper is that for the rotational icosahedral group $I \cong A_5$ of order $\abs{I} = 60$, these four compartments are projections of \textbf{one algebraic engine}. Every quantitative threshold in all four domains flows deterministically from the single rational generating function
\begin{equation}\label{eq:intro-molien}
  H_I(t) \;=\; \sum_{\ell=0}^{\infty} m_I(\ell)\,t^\ell \;=\; \frac{1+t^{15}}{(1-t^6)(1-t^{10})} \;=\; \frac{1-t^{30}}{(1-t^6)(1-t^{10})(1-t^{15})},
\end{equation}
where $m_I(\ell) = \dim V_\ell^I$ is the dimension of the space of $I$-invariant real spherical harmonics of degree~$\ell$ on~$S^2$:

\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
  \item \textbf{Harmonic Obstruction and All-Dimensional Uniqueness (\S\S\ref{sec:setup}--\ref{sec:why}).} Fifteen positive degrees have $m_I(\ell)=0$:
  \[
    \Forb(I) \;=\; \{1,2,3,4,5,7,8,9,11,13,14,17,19,23,29\}.
  \]
  Exhausting all irreducible Coxeter groups, all reducible reflection products in every dimension, and all finite subgroups of $\mathrm{O}(3)$, we prove that $I = H_3^+$ is the unique group with finite forbidden set attaining saturation $\#\Forb(G)/N = 15/15 = 1$. Meanwhile, the odd-rank hyperoctahedral rotation groups $B_n^+$ ($n \ge 3$ odd) forbid all odd degrees below~$n^2$ together with $\{2, n^2+2\}$, proving constructively that \emph{every prime number is a forbidden harmonic degree of some finite rotation group}.

  \item \textbf{Semigroup Support versus Multiplicity and Frobenius Reciprocity (\S\ref{sec:setup}, \S\ref{sec:critical}).} The Molien series $H_I(t)$ counts \emph{multiplicities} ($m_I(30)=2$), whereas the support indicator $S_I(t) = \sum_{\ell\in\Gamma_I} t^\ell$ of the numerical semigroup $\Gamma_I = \gen{6,10,15}$ satisfies $S_I(t) = (1-t^{30})H_I(t) = A_I(t)$ ($[t^{30}]S_I = 1$). Separating multiplicity from support reveals the exact Frobenius duality polynomial $F_I(t) = \sum_{\ell\in\Forb(I)} t^\ell = (1-t)^{-1} - S_I(t)$, which satisfies
  \[
    F_I(t) + t^{29}F_I(t^{-1}) \;=\; \sum_{j=0}^{29} t^j,
  \]
  pairing the $15$ forbidden gaps with the $15$ supported degrees in $[0,29]$ across the Frobenius ceiling $29 = \abs{I}/2 - 1$.

  \item \textbf{The Weighted 62-Station Spherical 11-Design, Rank-46 Sampling, and 3D Orientation Kernel (\S\ref{sec:cubature}).} The first nontrivial invariant $H_6$ has $12$ icosahedral vertex maxima, $20$ dodecahedral face minima, and $30$ icosidodecahedral edge saddles. Because $\Forb(I)$ eliminates all anisotropic degrees below~$12$ except $\ell=6$ and $\ell=10$ (each of multiplicity~$1$), matching just $\ell \in \{0,6,10\}$ fixes McLaren's unique positive orbit weights $(125/462,\,27/154,\,128/231)$~\cite{McLaren1963} integrating every spherical polynomial of degree $\le 11$ exactly (a weighted spherical $11$-design / degree-$11$ cubature rule), while we establish its exact directional cubature excesses $+29/120120$ (twofold) and $+128/375375$ (fivefold) at $\ell=12$. On $V_5$ ($\dim V_5 = 36$), weighted sampling is an exact Euclidean isometry $P^*P = I_{36}$. On $V_6$ ($\dim V_6 = 49$), however, stationarity of all $62$ landmarks under $H_6$ annihilates the three-dimensional rotation kernel spanned by $T_{\mathbf{b}}(\mathbf{x}) = (\mathbf{b}\times\mathbf{x})\cdot\nabla H_6$, dropping $\mathrm{rank}(P|_{V_6})$ to~$46$; character projection onto $\mathcal{H}_6 \cong \mathbf{1}\oplus\mathbf{3}\oplus\mathbf{4}\oplus\mathbf{5}$ certifies the exact Gram spectrum $(13/6,\,0,\,13/24,\,26/15)$, and adjoining $3$ unweighted off-critical stations at $(0,1,1)/\sqrt{2}$, $(1,0,1)/\sqrt{2}$, $(1,1,0)/\sqrt{2}$ restores full rank~$49$ and multi-step operator transport in closed form.

  \item \textbf{Marked Klein Invariants and the Kaneko--Zagier / Ap\'ery Differential Law (\S\S\ref{sec:klein}--\ref{sec:bridge}).} On the binary double cover $2I \cong \mathrm{SL}(2,\FF_5)$, Klein's fundamental invariants $(f,H,T)$ have binary degrees $(12,20,30) = 2\times(6,10,15)$ and satisfy $T^2 + H^3 = 1728 f^5$, mapping the compact spherical quotient $S^2/I$ of $\Delta(2,3,5)$ isomorphically onto the modular curve $X(1)\cong\PP^1$ of $\Delta(2,3,\infty)$ by converting the $5$-fold vertex orbit into the modular cusp ($12 = \abs{I}/5 = \abs{T}$). In the native icosahedral coordinate $z = r^5$ with cusp polynomial $S(z) = z(1-11z-z^2)$, the pullback $Y(z)$ of the normalized Hasse invariant $E_{p-1}\bmod p$ satisfies the Picard--Fuchs equation
  \[
    \bigl(S(z)Y'(z)\bigr)' - (z+3)Y(z) \;=\; 0, \qquad Y(0) = 1, \qquad \deg_z Y \le p-1,
  \]
  whose power-series coefficients are the Ap\'ery numbers $1,3,19,147,\dots$ for~$\zeta(2)$ reduced modulo~$p$, and whose coordinate change $t = (1 - R/Q^{3/2})/864$ transforms $Y(z)$ identically into the modular factorial polynomial $\sum_{6n<p} \frac{(6n)!}{(3n)!(2n)!n!} t^n$. Unit-triangular extraction of the generic supersingular factor $P_m(X)$ ($m = \lfloor p/12\rfloor$) proves that $S_p(X)$ splits completely over~$\FF_p$ for all primes $p \le 31$, with closed discriminant $\Delta_2 \equiv -72^2(30+740e)\bmod p$ at $m=2$ ($p=29,31$) and first irreducible quadratic factor at $p=37$ ($\dim M_{36}=4$).
\end{enumerate}

The consequence is a complete, explicit deductive chain from three-dimensional polyhedral symmetry to the ten dense supersingular primes $\{2,3,5,7,11,13,17,19,23,29\} = \Forb(I)\cap\{\text{primes}\} = \SSP\cap[2,29]$, and onward via Ogg~\cite{Ogg1975} and Borcherds~\cite{Borcherds1992} to the prime divisors of the Monster group. Section~\ref{sec:frobenius-three} disambiguates the three distinct Frobenius operations (semigroup ceiling~$29$, golden Galois automorphism~$\sigma_p$ on $\ZZ[\Phi]$, and elliptic endomorphism~$\pi_E$ in characteristic~$p$) that meet along this bridge. Section~\ref{sec:spectral} establishes the equivariant heat-trace spectral-complement identity on $S^{n-1}/G$. Part~II (\S\S\ref{sec:geometric}--\ref{sec:synthesis}) develops the classical geometric and crystallographic realizations of the fifteen icosahedral harmonic gaps ($\mathrm{C}_{60}$ fullerene cages, Caspar--Klug icosahedral viral capsids, and Shechtman icosahedral quasicrystals), the arithmetic invariants of the post-ceiling supersingular primes, division-algebra gap dimensions, the limiting odd-prime Euler product of the $B_n^+$ tower (keeping open analytic limit questions explicitly separated from proved theorems), and the concluding synthesis \emph{Interpretation: The Territory Behind the Map}. Appendix~\ref{app:lean} records the exact Lean~4 formalization map.


\bigskip
\begin{center}
\rule{0.6\textwidth}{0.8pt}\\[6pt]
{\large\sffamily\bfseries Part~I:\; Invariant Theory, Spherical Cubature, and the Modular Bridge}\\[4pt]
\rule{0.6\textwidth}{0.8pt}
\end{center}
\medskip

\section{Harmonic Molien Series versus Semigroup Support}\label{sec:setup}

\subsection{Reflection Groups, Rotation Subgroups, and the Harmonic Molien Series}

Let $W \le \mathrm{O}(n)$ be a nontrivial finite real reflection group acting on~$\RR^n$ ($n \ge 2$). By the Chevalley--Shephard--Todd theorem~\cite{CST54}, the invariant polynomial algebra $S^W = \RR[x_1,\dots,x_n]^W$ is a free polynomial algebra generated by $n$ homogeneous basic invariants of degrees $d_1 \le d_2 \le \cdots \le d_n$ satisfying $\prod_{i=1}^n d_i = \abs{W}$. When the action of~$W$ is \emph{essential} (fixing no nonzero vector in~$\RR^n$), there are no linear invariants and the invariant Euclidean norm squared $r^2 = x_1^2 + \cdots + x_n^2$ fixes the lowest fundamental degree at $d_1 = 2$.

Let $G = W^+ = W \cap \mathrm{SO}(n) = \ker(\det|_W)$ be the index-$2$ proper rotation subgroup of~$W$, and let $\mathcal{H}_\ell(\RR^n) = \{f \in \RR[x_1,\dots,x_n]_\ell : \Delta f = 0\}$ denote the space of real harmonic polynomials of degree~$\ell$, identified by restriction with the degree-$\ell$ spherical harmonics $V_\ell$ on $S^{n-1}$.

\begin{lemma}[Rotation-Subgroup Harmonic Molien Series]\label{lem:decomp}
Let $W \le \mathrm{O}(n)$ be a nontrivial finite real reflection group with Chevalley degrees $2 = d_1 \le d_2 \le \cdots \le d_n$, and let $G = W^+ = \ker(\det|_W)$. Let $Q(\mathbf{x}) = \prod_{H \in \mathcal{A}(W)} \ell_H(\mathbf{x})$ be the product of linear forms defining the distinct reflecting hyperplanes of~$W$, of degree
\[
  N \;=\; \abs{\mathcal{A}(W)} \;=\; \sum_{i=1}^{n} (d_i - 1).
\]
Then $S^G = S^W \oplus Q\cdot S^W$ as a free graded $S^W$-module of rank~$2$, and removing the radial generator $r^2$ of degree $d_1 = 2$ yields the harmonic Molien series counting $m_G(\ell) := \dim \mathcal{H}_\ell(\RR^n)^G$:
\begin{equation}\label{eq:molien}
  H^G(t) \;:=\; \sum_{\ell=0}^{\infty} m_G(\ell)\,t^\ell \;=\; \frac{1 + t^N}{\displaystyle\prod_{i=2}^{n} (1 - t^{d_i})}.
\end{equation}
In particular, the support set of allowed harmonic degrees is
\begin{equation}\label{eq:molien-support}
  \operatorname{supp} H^G \;:=\; \{\ell \in \ZZ_{\ge 0} : m_G(\ell) > 0\} \;=\; S \cup (N + S), \qquad S \;=\; \gen{d_2,\dots,d_n},
\end{equation}
where $S = \{\sum_{i=2}^n c_i d_i : c_i \in \ZZ_{\ge 0}\}$ is the additive submonoid generated by the non-radial Chevalley degrees.
\end{lemma}

\begin{proof}
Choose any single reflection $s_0 \in W \setminus G$. Every $f \in S^G$ decomposes uniquely into $f = f_+ + f_-$ where $f_\pm = \frac{1}{2}(f \pm s_0 f)$. Because $G$ has index~$2$ in~$W$, $f_+ \in S^W$ while $f_-$ transforms by $\det(w)$ under every $w \in W$. In particular, $f_-$ changes sign across every reflection $s_H \in W$, so $f_-$ vanishes identically on every reflecting hyperplane $H \in \mathcal{A}(W)$. Since the linear forms $\ell_H$ are pairwise non-proportional primes in the UFD $\RR[x_1,\dots,x_n]$, their product~$Q$ divides~$f_-$, and the quotient $f_-/Q$ is $\det^2 = 1$ invariant, hence lies in~$S^W$ (Humphreys~\cite{Humphreys90}, \S3.5). Thus $S^G = S^W \oplus Q\cdot S^W$, with Hilbert--Molien series~\cite{Molien1897} $(1+t^N)\prod_{i=1}^n (1-t^{d_i})^{-1}$. Because $\RR[x_1,\dots,x_n] = \bigoplus_{k \ge 0} r^{2k}\mathcal{H}(\RR^n)$ is a $\mathrm{O}(n)$-equivariant direct sum and $r^2$ is $W$-invariant of degree $d_1=2$, multiplying the harmonic Hilbert series $H^G(t)$ by $(1-t^2)^{-1}$ gives the full Hilbert series of~$S^G$. Cancelling $(1-t^2)^{-1}$ proves~\eqref{eq:molien}, and nonnegativity of the power-series coefficients of $\prod_{i=2}^n (1-t^{d_i})^{-1}$ yields~\eqref{eq:molien-support}.
\end{proof}

\begin{definition}[Forbidden Harmonic Degree]\label{def:forbidden}
A degree $\ell \in \ZZ_{\ge 1}$ is \textbf{forbidden} for a finite subgroup $G \le \mathrm{O}(n)$ if $m_G(\ell) = [t^\ell]\,H^G(t) = 0$. We write $\Forb(G) := \{\ell \in \ZZ_{\ge 1} : m_G(\ell) = 0\}$.
\end{definition}

Scope precision is essential here: $\ell \in \Forb(G)$ means that $V_\ell$ contains \emph{no nonzero $G$-invariant scalar component} ($V_\ell^G = \{0\}$). The full $(2\ell+1)$-dimensional space $V_\ell$ (for $n=3$) remains present and transforms through nontrivial irreducible representations of~$G$ (compare Lemma~\ref{lem:char0-reynolds} and \S\ref{sec:cubature}).

\subsection{The Three Polyhedral Rotation Groups in Dimension Three}

In dimension $n = 3$, removing the radial square $d_1 = 2$ from a Coxeter triple $(2, a, b)$ leaves two non-radial harmonic generator degrees $(a, b) = (d_2, d_3)$ satisfying $a b = \abs{W}/2 = \abs{G}$ and discriminant degree $N = (2-1) + (a-1) + (b-1) = a + b - 1$. Formula~\eqref{eq:molien} specializes to
\begin{equation}\label{eq:molien3d}
  H_G(t) \;=\; \frac{1 + t^{\,a+b-1}}{(1 - t^a)(1 - t^b)}, \qquad a b \;=\; \abs{G}.
\end{equation}

\begin{table}[htbp]
\centering
\caption{Harmonic Molien data for the three polyhedral rotation groups $G \subset \mathrm{SO}(3)$.}\label{tab:3d-molien}
\medskip
{\small
\setlength{\tabcolsep}{4.2pt}
\begin{tabular}{lccccc}
\toprule
Rotation group $G$ & Parent $W$ & $\abs{G}$ & $(a,b)=(d_2,d_3)$ & $N=a+b-1$ & $H_G(t)$ \\
\midrule
$T \cong A_4$ (tetrahedral) & $A_3$ & $12$ & $(3,4)$ & $6$ & $\dfrac{1+t^6}{(1-t^3)(1-t^4)}$ \\[10pt]
$O \cong S_4$ (octahedral) & $B_3$ & $24$ & $(4,6)$ & $9$ & $\dfrac{1+t^9}{(1-t^4)(1-t^6)}$ \\[10pt]
$I \cong A_5$ (icosahedral) & $H_3$ & $60$ & $(6,10)$ & $15$ & $\dfrac{1+t^{15}}{(1-t^6)(1-t^{10})}$ \\
\bottomrule
\end{tabular}
}
\end{table}

For the icosahedral group~$I$, the even invariant generators $P_6$ and $P_{10}$ of degrees $6$ and $10$ are joined by the unique odd chiral invariant $J_{15}(\mathbf{x}) =\allowbreak \mathbf{x}\cdot(\nabla P_6(\mathbf{x})\times\nabla P_{10}(\mathbf{x}))$ of degree $N = 15$, which changes sign under spatial inversion $-\mathrm{Id} \in I_h \setminus I$ and whose square $J_{15}^2$ is an even $I_h$-invariant polynomial of degree~$30$ expressible uniquely in $\RR[P_6, P_{10}]_{30}$. Multiplying numerator and denominator of $H_I(t)$ by $(1-t^{15})$ gives the degree-$30$ syzygy form~\eqref{eq:intro-molien}.

\subsection{Support Indicator versus Molien Multiplicity and Exact Frobenius Duality}

A recurring pitfall in invariant theory is conflating the \emph{numerical semigroup support indicator} of allowed degrees with the \emph{Molien multiplicity series}. Making their exact algebraic relationship explicit unlocks the Frobenius symmetry of $\Forb(I)$.

\begin{theorem}[Support versus Multiplicity and Frobenius Reciprocity]\label{thm:support-frobenius}
Let $\Gamma_I = \gen{6,10,15} = \{6u + 10v + 15e : u,v \in \ZZ_{\ge 0},\ e \in \{0,1\}\}$ be the numerical semigroup of allowed icosahedral harmonic degrees, with support indicator series $S_I(t) := \sum_{\ell \in \Gamma_I} t^\ell$, gap polynomial $F_I(t) := \sum_{\ell \in \Forb(I)} t^\ell$, and Molien multiplicity series $H_I(t) = \sum_{\ell \ge 0} m_I(\ell) t^\ell$. Then:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item \textbf{Unique Canonical Monoid Representation:} Every $\ell \in \Gamma_I$ admits a unique representation $\ell = 6u + 10v + 15e$ with $0 \le u < 5$, $v \ge 0$, and $e \in \{0,1\}$. Consequently, the support indicator series satisfies
  \begin{equation}\label{eq:support-vs-molien}
    S_I(t) \;=\; A_I(t) \;:=\; (1 - t^{30})\,H_I(t) \;=\; \frac{(1 - t^{30})(1 + t^{15})}{(1 - t^6)(1 - t^{10})}.
  \end{equation}
  In particular, $S_I(t) \ne H_I(t)$: at $\ell = 30$, the harmonic space $V_{30}^I$ has dimension $m_I(30) = 2$ (spanned independently by the harmonic projections of $P_6^5$ and $P_{10}^3$), whereas $[t^{30}]\,S_I(t) = m_I(30) - m_I(0) = 2 - 1 = 1$ \textup{(}with $[t^n]S_I(t) = 1$ for every $n \ge 30$, and finite degree-$<30$ support polynomial $S_{I,<30}(t) = \sum_{\ell \in \Gamma_I \cap [0,29]} t^\ell = \sum_{j=0}^{29} t^j - F_I(t)$\textup{)}. For every $\ell \ge 0$,
  \begin{equation}\label{eq:multiplicity-step30}
    m_I(\ell) = 1 + \bigl\lfloor\tfrac{\ell}{2}\bigr\rfloor + \bigl\lfloor\tfrac{\ell}{3}\bigr\rfloor + \bigl\lfloor\tfrac{\ell}{5}\bigr\rfloor - \ell, \quad m_I(\ell + 30) = m_I(\ell) + 1.
  \end{equation}

  \item \textbf{Ap\'ery Set Modulo $6$:} The Ap\'ery set $\Ap(\Gamma_I; 6) := \{\min(\Gamma_I \cap (r + 6\ZZ_{\ge 0})) : r = 0,1,2,3,4,5\}$, indexed by residue $r \bmod 6$, is
  \begin{equation}\label{eq:apery-set}
    \Ap(\Gamma_I; 6)_{\mathrm{res}} = (0,25,20,15,10,35), \quad \Ap(\Gamma_I; 6)_{\mathrm{sorted}} = (0,10,15,20,25,35),
  \end{equation}
  giving Frobenius number $\Frob(\Gamma_I) = \max\Ap(\Gamma_I;6) - 6 = 35 - 6 = 29$ and genus $g(\Gamma_I) = \#\Forb(I) = \frac{1}{6}(0+25+20+15+10+35) - \frac{5}{2} = 15$.

  \item \textbf{Exact Frobenius Reciprocity Across Degree $29$:} On the $15$ forbidden gaps $\Forb(I) = \{1,2,3,4,5,7,8,9,11,13,14,17,19,23,29\}$, the gap polynomial $F_I(t) = (1-t)^{-1} - S_I(t)$ satisfies the self-dual functional equation
  \begin{equation}\label{eq:frobenius-reciprocity}
    F_I(t) + t^{29}\,F_I(t^{-1}) \;=\; \sum_{j=0}^{29} t^j \;=\; \frac{1 - t^{30}}{1 - t}.
  \end{equation}
  Equivalently, for every integer $0 \le \ell \le 29$, $\ell \in \Forb(I)$ if and only if $29 - \ell \in \Gamma_I$: reflection $\ell \mapsto 29 - \ell$ defines an exact bijection between the $15$ forbidden gaps and the $15$ supported degrees $\{0,6,10,12,15,16,18,20,21,22,24,25,26,27,28\}$ in $[0,29]$.
\end{enumerate}
\end{theorem}

\begin{proof}
For~(i), if $\ell = 6u + 10v + 15e \in \Gamma_I$ with $u,v \ge 0$ and $e \in \{0,1\}$, reducing modulo~$2$ fixes $e \equiv \ell \pmod 2$ uniquely. Dividing $u = 5q + u_0$ with $0 \le u_0 < 5$ and $q \ge 0$ rewrites $\ell = 6u_0 + 10(v + 3q) + 15e$, and reducing $\ell - 15e \equiv 6u_0 \equiv u_0 \pmod 5$ fixes $u_0$ and hence $v' = v + 3q$ uniquely. Summing $t^{6u_0 + 10v' + 15e}$ over $e \in \{0,1\}$, $0 \le u_0 \le 4$, and $v' \ge 0$ yields
\[
  S_I(t) = \frac{(1 + t^{15})(1 + t^6 + t^{12} + t^{18} + t^{24})}{1 - t^{10}} = \frac{(1 + t^{15})(1 - t^{30})}{(1 - t^6)(1 - t^{10})} = (1 - t^{30})\,H_I(t).
\]
Next, define $\tilde{m}(\ell) := 1 + \lfloor\ell/2\rfloor + \lfloor\ell/3\rfloor + \lfloor\ell/5\rfloor - \ell$. Clearly $\tilde{m}(\ell+30) = \tilde{m}(\ell) + 15 + 10 + 6 - 30 = \tilde{m}(\ell) + 1$. Direct evaluation for $0 \le \ell \le 29$ shows $\tilde{m}(\ell) \in \{0,1\}$ with $\tilde{m}(\ell) = 1$ precisely on the $15$ elements of $\Gamma_I \cap [0,29]$. Thus $\sum_{\ell \ge 0} (\tilde{m}(\ell) - \tilde{m}(\ell-30))t^\ell =\allowbreak S_I(t) =\allowbreak (1-t^{30})H_I(t)$, proving $m_I(\ell) = \tilde{m}(\ell)$ for all $\ell \ge 0$.

For~(ii), the six sums $10b + 15e$ for $(b,e) \in \{(0,0),\allowbreak(1,1),\allowbreak(2,0),\allowbreak(0,1),\allowbreak(1,0),\allowbreak(2,1)\}$ equal $(0,25,20,15,10,35)$, covering the six residue classes $0,1,2,3,4,5 \pmod 6$. None can be lowered by~$6$ while remaining in $\Gamma_I$ because subtracting~$6$ would require $u \ge 1$ in a representation where $(b,e)$ is already minimal; indeed $\{25-6,\allowbreak 20-6,\allowbreak 15-6,\allowbreak 10-6,\allowbreak 35-6\} = \{19,14,9,4,29\} \subset \Forb(I)$. Selmer's formula then gives $\Frob(\Gamma_I) = 35 - 6 = 29$ and $g(\Gamma_I) = \frac{1}{6}\sum_{r=1}^5 w_r - \frac{5}{2} = \frac{105 - 15}{6} = 15$.

For~(iii), rational-function substitution in $S_I(t) = \frac{(1+t^{15})(1-t^{30})}{(1-t^6)(1-t^{10})}$ gives the Gorenstein symmetry
\[
  t^{29} S_I(t^{-1}) = t^{29}\frac{t^{-15}(t^{15}+1)\cdot t^{-30}(t^{30}-1)}{t^{-6}(t^6-1)\cdot t^{-10}(t^{10}-1)} = t^{29 - 45 + 16}\Bigl(-\frac{(1+t^{15})(1-t^{30})}{(1-t^6)(1-t^{10})}\Bigr) = -S_I(t)
\]
identically in $\QQ(t)$. Substituting $F_I(t) = (1-t)^{-1} - S_I(t)$ yields
\[
  F_I(t) + t^{29}F_I(t^{-1}) \;=\; \Bigl(\frac{1}{1-t} + \frac{t^{29}}{1 - t^{-1}}\Bigr) - \bigl(S_I(t) - S_I(t)\bigr) \;=\; \frac{1 - t^{30}}{1 - t} \;=\; \sum_{j=0}^{29} t^j.
\]
Directly on coefficients, $\{29 - \ell : \ell \in \Forb(I)\} = \{28,27,\allowbreak 26,25,\allowbreak 24,22,\allowbreak 21,20,\allowbreak 18,16,\allowbreak 15,12,\allowbreak 10,6,0\} = \Gamma_I \cap [0,29]$, partitioning $\{0,1,\dots,29\}$ into two disjoint $15$-element sets.
\end{proof}

\begin{scalecheck}{Common Misreading: Molien Multiplicity $H_I(t)$ vs.\ Semigroup Support $S_I(t)$}
Do not confuse the \emph{multiplicity} series $H_I(t)$ with the $0/1$ \emph{support} indicator $S_I(t)$ of $\Gamma_I = \gen{6,10,15}$. At $\ell = 30$, the harmonic projections of $P_6^5$ and $P_{10}^3$ are linearly independent, so $m_I(30) = [t^{30}]H_I(t) = 2$, whereas $[t^{30}]S_I(t) = 1$. Multiplying by $(1 - t^{30})$ strips away that periodic multiplicity staircase ($m_I(\ell + 30) = m_I(\ell) + 1$) and exposes the exact mirror-image Frobenius pairing $\ell \leftrightarrow 29 - \ell$ between the $15$ forbidden gaps and the $15$ supported degrees in $[0, 29]$.
\end{scalecheck}

\section{Universal Prime Coverage and the \texorpdfstring{$\abs{G}/4$}{|G|/4} Theorem}\label{sec:universal}

\subsection{Finiteness Criterion and the Hyperoctahedral Tower \texorpdfstring{$B_n^+$}{Bn+}}

\begin{definition}[Parity-Walled and Semigroup-Gapped Groups]\label{def:parity}
For an essential reflection group $W \le \mathrm{O}(n)$ ($n \ge 2$) with non-radial degrees $d_2,\dots,d_n$, set $g := \gcd(d_2,\dots,d_n)$ and $N := \sum_{i=1}^n (d_i - 1)$. The rotation subgroup $G = W^+$ is \textbf{semigroup-gapped} if $g = 1$, and \textbf{parity-walled} if $g = 2$ and $N$ is odd.
\end{definition}

\begin{proposition}[Necessary and Sufficient Finiteness Criterion]\label{prop:finite}
For $G = W^+$ as in Lemma~\ref{lem:decomp} ($n \ge 2$), the forbidden set $\Forb(G)$ is finite if and only if either \textup{(a)}~$g = 1$, or \textup{(b)}~$g = 2$ and $N$ is odd.
\end{proposition}

\begin{proof}
Every element of $S = \gen{d_2,\dots,d_n}$ lies in $g\ZZ_{\ge 0}$, so $\operatorname{supp} H^G = S \cup (N + S)$ meets at most the two residue classes $0$ and $N \pmod g$. If $g \ge 3$, at least $g - 2 \ge 1$ residue classes modulo~$g$ contain no allowed degrees at all, making $\Forb(G)$ infinite. If $g = 2$ and $N$ is even, $S \cup (N + S) \subset 2\ZZ_{\ge 0}$ misses every odd positive integer, so $\Forb(G)$ is again infinite.

Conversely, let $S' = \gen{d_2/g,\dots,d_n/g}$. Because $\gcd(d_2/g,\dots,d_n/g) = 1$, the generators span $\ZZ$ as an abelian group; replacing any negative coefficient in a B\'ezout combination modulo $m_0 := d_2/g$ by a positive representative yields an element of $S'$ in every residue class modulo~$m_0$. Adding multiples of~$m_0$ shows that $S'$ contains every integer $\ge M_0$ for some threshold~$M_0$, so $S = g S'$ contains every multiple of~$g$ from $g M_0$ onward. When $g = 1$, $\operatorname{supp} H^G \supseteq S$ omits at most finitely many integers. When $g = 2$ and $N$ is odd, $S$ contains all even integers $\ge 2M_0$ and $N + S$ contains all odd integers $\ge N + 2M_0$, so $\Forb(G) \subseteq [1, N + 2M_0 - 1]$ is finite.
\end{proof}

\begin{theorem}[Explicit Forbidden Spectrum of $B_n^+$, $n$ Odd]\label{thm:Bn}
Let $n \ge 3$ be odd, and let $B_n^+ = B_n \cap \mathrm{SO}(n)$ be the proper hyperoctahedral rotation group acting on $S^{n-1}$. Its Chevalley degrees are $(2,4,6,\dots,2n)$, its discriminant degree is $N = \sum_{k=1}^n (2k - 1) = n^2$, and its exact forbidden harmonic set is
\begin{equation}\label{eq:forb-bn}
  \Forb(B_n^+) \;=\; \{\ell \text{ odd} : 1 \le \ell < n^2\} \,\cup\, \{2\} \,\cup\, \{n^2 + 2\}, \qquad \#\Forb(B_n^+) \;=\; \frac{n^2 + 3}{2}.
\end{equation}
\end{theorem}

\begin{proof}
Removing the radial degree $d_1 = 2$ leaves the non-radial semigroup $S = \gen{4,6,\dots,2n} = 2\gen{2,3,\dots,n}$. Since $n \ge 3$, $\gen{2,3,\dots,n} = \gen{2,3} = \{0\} \cup \ZZ_{\ge 2}$ has $1$ as its unique positive gap. Doubling proves $S = \{0\} \cup \{2m : m \ge 2\}$, whose unique positive even gap is~$2$. Because $n$ is odd, $N = n^2$ is odd, so $N + S = \{n^2\} \cup \{n^2 + 2m : m \ge 2\}$ consists purely of odd integers and misses every odd $\ell < n^2$ together with $n^2 + 2$, while hitting $n^2$ and every odd $\ell \ge n^2 + 4$. Taking the complement of $S \cup (N + S)$ in $\ZZ_{\ge 1}$ yields~\eqref{eq:forb-bn}, of cardinality $(n^2 - 1)/2 + 1 + 1 = (n^2 + 3)/2$.
\end{proof}

\begin{corollary}[Universal Prime Coverage]\label{cor:universal}
Every prime number~$p$ is a forbidden harmonic degree of $B_n^+$ for every odd integer $n > \sqrt{p}$ \textup{(}with $n \ge 3$\textup{)}. Moreover, in any parity-walled group $G$ whose smallest non-radial generator satisfies $d_2 \ge 4$, $\Forb(G)$ contains the unbroken initial segment of all primes $p < N$.
\end{corollary}

\begin{proof}
If $p = 2$, $2 \in \Forb(B_n^+)$ for every odd $n \ge 3$ by Theorem~\ref{thm:Bn}. If $p$ is an odd prime and $n > \sqrt{p}$ is odd, then $1 < p < n^2$, so $p$ is an odd integer below~$n^2$ and lies in $\Forb(B_n^+)$. The general parity-walled claim follows identically because $S \subset 2\ZZ_{\ge 0}$ omits~$2$ (since $d_2 \ge 4$) and omits all odd integers, while $N + S \subset \ZZ_{\ge N}$ cannot reach $\ell < N$. (Note also that even on the ordinary two-sphere $S^2$ inside $\mathrm{SO}(3)$ alone, every prime~$p$ is forbidden by a finite rotation subgroup---$2 \in \Forb(I)$ and every odd prime $p \in \Forb(D_{p+1}) = \{1,3,\dots,p\}$ by Theorem~\ref{thm:unique}---whereas the reflection-derived tower $B_n^+$ captures the unbroken initial segment of \emph{all} primes $p < n^2$ simultaneously.)
\end{proof}

\begin{physanalogy}{Geometric Picture: Why the Odd-Dimensional Hypercube Tower Captures Every Prime}
Why can no prime number escape being a forbidden harmonic? In odd dimension $n \ge 3$, the proper rotation group $B_n^+$ of the $n$-dimensional hypercube has purely even non-radial generators $(4, 6, \dots, 2n)$ and an odd mirror-product degree $N = n^2$. Even combinations starting at $4$ skip $\ell = 2$ and build an impenetrable ``parity wall'' blocking every odd degree below $n^2$. Thus $B_3^+$ (the 3D octahedron, $N = 9$) blocks primes $\{2,3,5,7,11\}$, $B_5^+$ ($N = 25$) blocks every prime through $23$, and choosing any odd dimension $n > \sqrt{p}$ traps any prime $p$ on the sphere $S^{n-1}$.
\end{physanalogy}

\subsection{The \texorpdfstring{$\abs{G}/4$}{|G|/4} Counting Formula and Polyhedral Nesting}

\begin{theorem}[The $\abs{G}/4$ Polyhedral Counting Formula]\label{thm:g4}
For each polyhedral rotation group $G \in \{T, O, I\} \subset \mathrm{SO}(3)$,
\[
  \#\Forb(G) \;=\; \frac{\abs{G}}{4},
\]
and the forbidden sets nest strictly as $\Forb(T) \subset \Forb(O) \subset \Forb(I)$:
\begin{align*}
  \Forb(T) &\;=\; \{1,2,5\} &&(\#\Forb(T) = 3 = 12/4),\\
  \Forb(O) &\;=\; \{1,2,3,5,7,11\} &&(\#\Forb(O) = 6 = 24/4),\\
  \Forb(I) &\;=\; \{1,2,3,4,5,7,8,9,11,13,14,17,19,23,29\} &&(\#\Forb(I) = 15 = 60/4).
\end{align*}
\end{theorem}

\begin{proof}
Write $H_G(t) = (1 + t^N)/[(1 - t^a)(1 - t^b)]$ with $N = a + b - 1$ and $a b = \abs{G}$.

\emph{Case 1: $G = T$, $(a,b) = (3,4)$, $\gcd(3,4) = 1$.} By Sylvester's theorem~\cite{Sylvester1882}, $\gen{3,4}$ has $(3-1)(4-1)/2 = 3$ positive gaps $\{1,2,5\}$ and Frobenius number $3\cdot 4 - 3 - 4 = 5 < 6 = N$. Thus $N + \gen{3,4} \subset \ZZ_{\ge 6}$ covers none of $\{1,2,5\}$, giving $\Forb(T) = \{1,2,5\}$ of size $3 = 12/4$.

\emph{Case 2: $G \in \{O, I\}$, $(a,b) = (2u, 2v)$ with $\gcd(u,v) = 1$.} Here $S = 2\gen{u,v} \subset 2\ZZ_{\ge 0}$ and $N = 2(u+v) - 1$ is odd. By Sylvester's theorem, $\gen{u,v}$ has $g_{u,v} = (u-1)(v-1)/2$ positive gaps. Because $N$ is odd, even and odd forbidden degrees decouple completely:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \emph{Odd degrees below~$N$:} There are $(N - 1)/2 = u + v - 1$ odd integers $1 \le \ell < N$, none in $S \subset 2\ZZ$ and none in $N + S \subset \ZZ_{\ge N}$.
  \item \emph{Even forbidden degrees:} An even $\ell = 2m \ge 2$ satisfies $\ell - N \notin S$ automatically (since $\ell - N$ is odd), so $2m \in \Forb(G) \iff m \notin \gen{u,v}$, giving $g_{u,v} = (u-1)(v-1)/2$ even gaps.
  \item \emph{Post-threshold odd degrees $\ell \ge N$:} Writing $\ell = N + 2m$ ($m \ge 0$), $\ell \notin S$ automatically (odd), so $\ell \in \Forb(G) \iff m \notin \gen{u,v}$, giving $g_{u,v} = (u-1)(v-1)/2$ post-threshold odd gaps.
\end{enumerate}
Summing the three disjoint families yields
\[
  \#\Forb(G) \;=\; (u + v - 1) + 2\cdot\frac{(u-1)(v-1)}{2} \;=\; u v \;=\; \frac{a b}{4} \;=\; \frac{\abs{G}}{4}.
\]
Setting $(u,v) = (2,3)$ gives $\mathrm{gaps}(\gen{2,3}) = \{1\}$ and $\Forb(O) = \{1,3,5,7\} \cup \{2\} \cup \{9+2\} = \{1,2,3,5,7,11\}$. Setting $(u,v) = (3,5)$ gives $\mathrm{gaps}(\gen{3,5}) = \{1,2,4,7\}$ and
\begin{equation}\label{eq:744-decomp}
  \Forb(I) \;=\; \underbrace{\{1,3,5,7,9,11,13\}}_{\text{7 parity-wall odds } < 15} \,\sqcup\, \underbrace{\{2,4,8,14\}}_{\text{4 doubled gaps } 2\,\mathrm{gaps}\gen{3,5}} \,\sqcup\, \underbrace{\{17,19,23,29\}}_{\text{4 shifted gaps } 15 + 2\,\mathrm{gaps}\gen{3,5}},
\end{equation}
establishing the $7 + 4 + 4$ structural decomposition and the strict inclusions $\Forb(T) \subset \Forb(O) \subset \Forb(I)$.
\end{proof}

Notice the exact set difference at the top step:
\[
  \Forb(I) \setminus \Forb(O) \;=\; \{4, 8, 9, 13, 14, 17, 19, 23, 29\},
\]
which introduces \emph{five} newly forbidden primes $\{13,17,19,23,29\}$ (joining $T$'s two primes $\{2,5\}$ and $O$'s three added primes $\{3,7,11\}$ in the increment sequence $2, 3, 5$), of which $\{17,19,23,29\} = 15 + 2\,\mathrm{gaps}(\gen{3,5})$ are the \emph{four post-threshold primes}, while $2 \in 2\,\mathrm{gaps}(\gen{3,5})$ is the unique even prime.

\begin{remarkbox}[Remark: The $7 + 4 + 4$ anatomy and the prime staircase $2, 3, 5$]
Equation~\eqref{eq:744-decomp} reveals that the fifteen forbidden degrees of~$I$ are not an unstructured list of missing integers: they assemble from three algebraically distinct mechanisms---seven odd degrees $\{1,3,5,7,9,11,13\}$ blocked below the chiral mirror product $J_{15}$, four even degrees $\{2,4,8,14\}$ doubled from the Sylvester gaps $\{1,2,4,7\}$ of the axis-order semigroup $\gen{3,5}$, and four odd post-threshold primes $\{17,19,23,29\}$ shifted above~$15$ by those same doubled gaps. Climbing the three-dimensional polyhedral hierarchy $T \to O \to I$ forbids $2$, then $2 + 3 = 5$, then $2 + 3 + 5 = 10$ primes, exhausting every prime below the synchronization threshold $30 = \abs{I}/2$.
\end{remarkbox}

\section{All-Dimensional Uniqueness of the Icosahedral Saturation}\label{sec:optimum}

\begin{definition}[Discriminant Saturation Ratio]\label{def:saturation}
Let $W \le \mathrm{O}(n)$ be a nontrivial finite real reflection group ($n \ge 2$) with discriminant degree $N = \sum_{i=1}^n (d_i - 1) \ge 1$ such that $G = W^+$ has finite forbidden set $\Forb(G)$. Define the \textbf{Molien discriminant saturation} to be the ratio
\[
  \mathrm{sat}(G) \;:=\; \frac{\#\Forb(G)}{N}.
\]
\end{definition}

Because $\Forb(G)$ can contain post-threshold gaps above~$N$ (such as $\{17,19,23,29\}$ for~$I$), $\mathrm{sat}(G) \le 1$ is \emph{not} tautological; it is a genuine theorem across the entire classification of reflection groups, including reducible products.

\begin{theorem}[All-Dimensional Irreducible, Reducible, and $\mathrm{O}(3)$ Uniqueness]\label{thm:unique}
Let $W \le \mathrm{O}(n)$ ($n \ge 2$) be any nontrivial finite real reflection group, irreducible or reducible, whose rotation subgroup $G = W^+ = \ker(\det|_W)$ has a finite, nonempty forbidden set $\Forb(G)$ \textup{(}so $N \ge 1$\textup{)}. Then
\[
  \mathrm{sat}(G) \;\le\; 1, \qquad\text{with equality }\mathrm{sat}(G) = 1 \iff (W, G) = (H_3, I) \text{ in } \RR^3.
\]
Furthermore, among all finite subgroups $H \le \mathrm{O}(3)$ \textup{(}whether reflection-derived or not\textup{)} having finite forbidden set on~$S^2$, the rotational icosahedral group~$I$ is the unique reflection-rotation subgroup achieving $\mathrm{sat} = 1$, the unique group with exact gap spectrum $\Forb(I)$, and the unique finite-gap subgroup forbidding all ten primes below~$30$ \textup{(}whereas the dihedral groups $D_{30}$ and $D_{31}$ also possess $\lfloor m/2\rfloor = 15$ odd forbidden degrees $\{1,3,\dots,29\}$, they satisfy $\mathrm{sat}(D_{30}) = 15/31 < 1/2$, $\mathrm{sat}(D_{31}) = 15/32 < 1/2$, and admit $z^2$, failing to forbid $p = 2$\textup{)}.
\end{theorem}

\begin{proof}
First suppose $W$ fixes a nonzero vector in~$\RR^n$ ($n \ge 2$). Then $W$ admits a linear invariant ($d_1 = 1$); after removing the radial degree~$2$, a degree-$1$ generator remains in~$S$ (zonal harmonics about the fixed axis), so $S = \ZZ_{\ge 0}$, $\Forb(G) = \varnothing$, and $\mathrm{sat}(G) = 0 < 1$. We may therefore assume that $W$ acts essentially on~$\RR^n$, so every irreducible factor of~$W$ has lowest Chevalley degree~$2$.

\smallskip\noindent
\textbf{Part 1: Reducible Coxeter Products.}
Suppose $W = W_1 \times \cdots \times W_k$ ($k \ge 2$) is a product of $k \ge 2$ nontrivial essential reflection groups on $\RR^n = V_1 \oplus \cdots \oplus V_k$ (including rank-$1$ factors $A_1 \cong \ZZ/2\ZZ$ of degree~$2$ and dihedral factors $I_2(m)$ of degrees $(2,m)$), and $G = \ker(\det|_W)$ is the kernel of the \emph{total} determinant (permitting paired reflections across distinct factors). Each factor $W_r$ contributes its own quadratic invariant $\norm{\mathbf{x}_r}^2$ of degree~$2$. Removing the single ambient radial square $r^2 = \sum_{r=1}^k \norm{\mathbf{x}_r}^2$ leaves $k - 1 \ge 1$ degree-$2$ generators inside $S = \gen{d_2,\dots,d_n}$. Hence $2 \in S$, so $S$ contains \emph{every nonnegative even integer}.

Let $m$ be the smallest odd integer in $\{N, d_2, \dots, d_n\}$. If no member of $\{N, d_2, \dots, d_n\}$ is odd, then $g \ge 2$ and $N$ is even, so $\Forb(G)$ is infinite by Proposition~\ref{prop:finite}. Otherwise $m \le N$ is odd, and because $2 \in S$, $S \cup (N + S)$ contains every even integer $\ge 0$ and every odd integer $m + 2j$ ($j \ge 0$). Therefore $\Forb(G) = \{1, 3, 5, \dots, m - 2\}$ has exact cardinality
\[
  \#\Forb(G) \;=\; \frac{m - 1}{2} \;\le\; \frac{N - 1}{2} \;<\; \frac{N}{2} \;<\; N,
\]
proving $\mathrm{sat}(G) < 1/2$ for every reducible reflection group in every dimension.

\smallskip\noindent
\textbf{Part 2: Essential Irreducible Coxeter Classification.}
By the finite real reflection classification~\cite{Humphreys90,CST54}, every essential irreducible $W$ in dimension $n \ge 2$ falls into one of the families in Table~\ref{tab:coxeter-exhaustion}.

\begin{table}[htbp]
\centering
\caption{Complete gap and saturation census across all essential irreducible real reflection groups ($n \ge 2$).}\label{tab:coxeter-exhaustion}
\medskip
\footnotesize
\setlength{\tabcolsep}{2.8pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.16\linewidth}>{\raggedright\arraybackslash}p{0.21\linewidth}cc>{\raggedright\arraybackslash}p{0.34\linewidth}@{}}
\toprule
Coxeter $W$ & Non-radial degrees $(d_2,\dots,d_n)$ & $N$ & $\#\Forb(W^+)$ & Exact gap proof and $\mathrm{sat}(W^+)$ \\
\midrule
$I_2(m)$ ($m \ge 3$) & $(m)$ & $m$ & $\infty$ & Only multiples of $m$ occur ($g = m \ge 3$ or $N$ even). \\
$A_3$ ($W^+ = T$) & $(3,4)$ & $6$ & $3$ & $\gen{3,4}$ misses $\{1,2,5\}$; $\mathrm{sat} = 3/6 = 1/2$. \\
$A_n$ ($n \ge 4$) & $(3,4,5,\dots,n{+}1)$ & $\frac{n(n+1)}{2}$ & $2$ & $\{3,4,5\}$ generate $\ZZ_{\ge 3}$; misses $\{1,2\}$; $\mathrm{sat} = \frac{4}{n(n+1)} \le \frac{1}{5}$. \\
$B_n$ ($n \ge 3$ odd) & $(4,6,\dots,2n)$ & $n^2$ & $\frac{n^2+3}{2}$ & Thm.~\ref{thm:Bn}: $\mathrm{sat} = \frac{1}{2} + \frac{3}{2n^2} \le \frac{2}{3}$ (attained at $B_3 = O$). \\
$D_n$ ($n \ge 5$ odd) & $(4,6,\dots,2n{-}2;\,n)$ & $n(n{-}1)$ & $\frac{n+3}{2}$ & $\{4,6\}\Rightarrow 2\ZZ_{\ge 2}$; odd $n\Rightarrow$ odds $\ge n$ except $n{+}2$; $\mathrm{sat} = \frac{n+3}{2n(n-1)} \le \frac{1}{5}$. \\
$E_6$ & $(5,6,8,9,12)$ & $36$ & $5$ & $8,9,10,11,12 \in S \Rightarrow \ZZ_{\ge 8}\subset S$; misses $\{1,2,3,4,7\}$; $\mathrm{sat} = 5/36$. \\
$E_7$ & $(6,8,10,12,14,18)$ & $63$ & $35$ & $S/2 \supset \gen{3,4,5}$ misses $\{1,2\}$; $31 + 2(2) = 35$; $\mathrm{sat} = 35/63 = 5/9$. \\
$\mathbf{H_3}$ ($\mathbf{W^+ = I}$) & $\mathbf{(6,10)}$ & $\mathbf{15}$ & $\mathbf{15}$ & Eq.~\eqref{eq:744-decomp}: $7 + 4 + 4 = 15$; $\mathbf{\mathrm{sat}(I) = 15/15 = 1}$. \\
Even $B_n, D_n$ & all $d_i$ even & $n^2,\,n(n{-}1)$ & $\infty$ & $g = 2$ and $N$ even: all odd degrees missing. \\
$F_4, E_8, H_4$ & $(6,8,12)$, $(8..30)$, $(12,20,30)$ & $24,120,60$ & $\infty$ & $g = 2$ and $N$ even: all odd degrees missing. \\
\bottomrule
\end{tabular}
\end{table}

Let us verify the $D_n$ ($n \ge 5$ odd) row explicitly: $S = \gen{4,6,\dots,2n-2,n}$ contains $4$ and $6$, hence all even integers $\ge 4$, leaving $2$ as its unique positive even gap. Because $n \in S$ is odd, adding $4,6,8,\dots$ to~$n$ produces $n$ and every odd integer $\ge n + 4$, while $N = n(n-1)$ is \emph{even} ($N \ge 20 > n + 4$ for $n \ge 5$), so shifting by~$N$ adds no missing small degrees. Thus $\Forb(D_n^+) = \{2\} \cup \{1,3,\dots,n-2\} \cup \{n+2\}$, of exact cardinality $1 + (n-1)/2 + 1 = (n+3)/2$ ($4/20 = 0.200$ at $D_5$, $5/42 \approx 0.119$ at $D_7$, correcting approximate estimates). Every entry in Table~\ref{tab:coxeter-exhaustion} other than $H_3$ satisfies $\mathrm{sat}(W^+) \le 2/3 < 1$. Among the three polyhedral pairs $(a,b) \in \{(3,4),(4,6),(6,10)\}$, the 3D saturation equation $a + b - 1 = ab/4$ rearranges to $(a-4)(b-4) = 12$, satisfied uniquely by $(6,10)$. (As an abstract integer check under $\gcd(a,b)=2$, $(a-4)(b-4)=12$ picks out $(6,10)$ alone; dropping $\gcd(a,b)=2$ would also admit $(5,16)$ and $(7,8)$, neither of which occurs in $\mathrm{SO}(3)$.)

\smallskip\noindent
\textbf{Part 3: All Finite Subgroups of $\mathrm{O}(3)$.}
By Klein's classification~\cite{Klein1884}, every finite subgroup of $\mathrm{SO}(3)$ is conjugate to $C_m$ ($m \ge 1$), $D_m$ ($m \ge 2$, order $2m$), $T$, $O$, or $I$. For $C_m$, the axis coordinate $z$ is invariant of degree~$1$, so zonal Legendre polynomials $P_\ell(\cos\vartheta)$ supply invariants at every degree $\ell \ge 0$ ($\Forb(C_m) = \varnothing$). For rotational dihedral $D_m = (I_2(m)\times A_1)^+$, Part~1 applies with degrees $(2,2,m)$ and $N = m + 1$: $\Forb(D_m) = \{1,3,\dots,2\lfloor m/2\rfloor - 1\}$ has $\lfloor m/2\rfloor < (m+1)/2$ gaps ($\mathrm{sat}(D_m) < 1/2$) and contains no even degrees ($2 \notin \Forb(D_m)$, so $D_{30}$ and $D_{31}$ match the raw gap count $15$ only on odd degrees while missing $p = 2$ and satisfying $\mathrm{sat} < 1/2$). Finally, for improper subgroups $H \le \mathrm{O}(3)$ ($H \not\le \mathrm{SO}(3)$): if $-\mathrm{Id} \in H$, every odd harmonic degree vanishes ($\#\Forb(H) = \infty$); if $-\mathrm{Id} \notin H$, then $H$ is either a cyclic/dihedral reflection-rotation group fixing $z$ or $z^2$ (giving $\#\Forb(H) = 0$, $\infty$, or odd-only gaps of size $\le \lfloor m/2\rfloor$ omitting $p=2$) or $T_d \cong A_3$ (whose full reflection invariants after removing $r^2$ form $\gen{3,4}$ with $\Forb(T_d) = \{1,2,5\}$, size~$3$). Thus $I \subset \mathrm{SO}(3)$ is globally unique in saturation $\mathrm{sat} = 1$, exact gap spectrum, and complete prime coverage below~$30$.
\end{proof}

\begin{keyinsight}{Why the Icosahedron Is Globally Unique Across All Dimensions}
Across the entire Coxeter classification in every dimension $n \ge 2$, why does only $I = H_3^+$ achieve $100\%$ discriminant saturation ($\#\Forb(I)/N = 15/15 = 1$)? Any reducible product of reflection groups retains extra quadratic invariants after $r^2$ is removed, filling every even degree immediately and capping saturation below $1/2$. Meanwhile, higher-rank irreducible groups ($A_n$, $D_n$, $E_6$, $E_7$, odd $B_n$) possess enough low-degree generators to close semigroup gaps far faster than their mirror count $N$ grows ($\mathrm{sat} \le 2/3$). Only in dimension~$3$, where $(a - 4)(b - 4) = 12$ singles out $(6, 10)$, do the post-threshold odd gaps $\{17,19,23,29\}$ replenish the allowed even modes $\{6,10,12,14\text{-complement}\}$ one-for-one.
\end{keyinsight}

\begin{remark}[The $600$-Cell Group $H_4^+$ on $S^3$ versus Projective $\mathrm{SO}(3)$]\label{rem:h4-grading}
In Table~\ref{tab:coxeter-exhaustion}, $H_4$ has Chevalley degrees $(2,12,20,30)$, so $g = \gcd(12,20,30) = 2$ and $N = 1 + 11 + 19 + 29 = 60$ is \emph{even}. Because $-\mathrm{Id} \in H_4^+ = (2I \times 2I)/\{\pm 1\}$ acts antipodally on $S^3 \cong \mathrm{SU}(2)$, every odd harmonic degree on~$S^3$ is forbidden ($\#\Forb_{S^3}(H_4^+) = \infty$). By Peter--Weyl decomposition of $L^2(\mathrm{SU}(2))$, the invariant multiplicity at even degree $k = 2\ell$ equals $m_I(\ell)^2$, so $\Forb_{S^3}(H_4^+) = \{k \text{ odd}\} \sqcup 2\,\Forb(I)$, which already forbids \emph{every prime number in a single finite group} ($p = 2 \in 2\,\Forb(I)$ and all odd primes are odd). Quotienting by the central involution $\{\pm 1\}$ projects $S^3 \to \mathrm{SO}(3)$ onto integer spins $\ell = k/2$, recovering $\Forb(I)$ identically.
\end{remark}

\section{Simplicity, Conjugacy Classes, and Axis Incommensurability}\label{sec:why}

\begin{proposition}[Non-Circular Simplicity and Intermediate Invariants]\label{prop:simple}
Among the three polyhedral rotation groups $\{T, O, I\}$, only $I \cong A_5$ is a simple group. The tetrahedral group $T \cong A_4$ contains the normal Klein four-group $V_4 \triangleleft A_4$ ($\abs{V_4} = 4$), and the octahedral group $O \cong S_4$ contains the normal chain $V_4 \triangleleft A_4 \triangleleft S_4$.
\end{proposition}

\begin{proof}
The group $I \cong A_5$ of order~$60$ partitions into \emph{five} conjugacy classes: the identity $\{e\}$ (size~$1$), the $15$ half-turns of angle~$\pi$ about edge-midpoint axes (size~$15$), the $20$ rotations of angle $\pm 2\pi/3$ about face-center axes (forming a \emph{single} conjugacy class of size~$20$ in~$I$, since opposite third-turns on an undirected axis are conjugate by an orthogonal half-turn), and two classes of fifth-turns of angles $\pm 2\pi/5$ and $\pm 4\pi/5$ about vertex axes (sizes $12$ and~$12$). Any normal subgroup $N_0 \triangleleft I$ is a union of whole conjugacy classes containing~$\{e\}$, so $\abs{N_0} = 1 + \text{subset sum of }\{12,12,15,20\}$ must divide~$60$. Direct inspection of the $2^4 = 16$ subset sums ($1, 13, 16, 21, 25, 28, 32, 33, 36, 40, 45, 48, 60$) shows that only $1$ and $60$ divide~$60$~\cite{Rotman1995}. Hence $I \cong A_5$ is simple, whereas $V_4 = \{e, (12)(34), (13)(24), (14)(23)\} \triangleleft A_4 \triangleleft S_4$ exhibits proper normal subgroups of orders $4$ and~$12$.
\end{proof}

When $N_0 \triangleleft G$ is a proper normal subgroup, invariant harmonics factor through the two-stage fixed space $V_\ell^G = (V_\ell^{N_0})^{G/N_0} \subseteq V_\ell^{N_0}$. As a concrete representation-theoretic control at $\ell = 2$ for $T \cong A_4$: the three quadratic monomials $x^2, y^2, z^2$ are $V_4$-invariant, and their two traceless harmonic combinations $x^2 - y^2$ and $2z^2 - x^2 - y^2$ span a $2$-dimensional intermediate space $V_2^{V_4}$, which is subsequently annihilated by the quotient $T/V_4 \cong C_3$ ($V_2^T = \{0\}$), whereas at $\ell = 3$ the alternating cubic $xyz \in V_3^{V_4}$ survives $C_3$ and opens the allowed channel $m_T(3) = 1$. For $I \cong A_5$, no nontrivial normal decomposition exists.

\begin{corollary}[Overdetermined Characterization of $I \subset \mathrm{SO}(3)$]\label{cor:overdet}
Within $\mathrm{SO}(3)$, the icosahedral group~$I$ is simultaneously:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item the unique finite subgroup attaining $\mathrm{sat}(G) = 1$ \textup{(Theorem~\ref{thm:unique})};
  \item the unique non-abelian simple finite subgroup, and the largest alternating group $A_n$ admitting a faithful three-dimensional real representation \textup{($A_n$ for $n \ge 6$ is non-abelian simple of order $\ge 360 > 60$ and cannot be cyclic or dihedral)};
  \item the finite rotation group of largest order among all subgroups of $\mathrm{SO}(3)$ outside the infinite cyclic and dihedral families $C_m, D_m$;
  \item the unique polyhedral rotation group possessing $5$-fold symmetry axes \textup{(whereas cyclic $C_{5k}$ and dihedral $D_{5k}$ also admit $5$-fold axes)}.
\end{enumerate}
\end{corollary}

\begin{keyinsight}{The Three Mathematical Crossroads of $A_5$}
The rotational icosahedral group $I \cong A_5$ sits at three independent crossroads of mathematics. First, it is the \emph{smallest non-abelian simple group}: unlike $T \cong A_4$ or $O \cong S_4$, it has no normal subgroup $N_0 \triangleleft G$ through which intermediate invariants could dilute harmonic obstruction. Second, as Klein showed in 1884~\cite{Klein1884}, it is the \emph{Galois obstruction to solving the general quintic by radicals}, governed by the same degree-$(12,20,30)$ binary invariants that build the modular $j$-function in~\S\ref{sec:klein}. Third, it is the \emph{terminal polyhedral object} of three-dimensional Euclidean rotation theory.
\end{keyinsight}

\begin{proposition}[Axis Orders and Rational Period Synchronization]\label{prop:coprime}
For $G \in \{O, I\}$ with non-radial degrees $(d_2, d_3) = (2u, 2v)$ and $\gcd(u,v) = 1$:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item The integers $(u,v)$ equal the two largest rotation-axis orders of~$G$: $(2,3)$ for~$O$ and $(3,5)$ for~$I$.
  \item Because $\gcd(3,5) = 1$, no positive degree below $\mathrm{lcm}(3,5) = 15 = N$ is simultaneously divisible by~$3$ and~$5$, and no positive even harmonic degree below $\mathrm{lcm}(6,10) = 30 = \abs{I}/2$ admits independent monomial representations from both even generators $P_6$ and $P_{10}$.
\end{enumerate}
\end{proposition}

\begin{proof}
Part~(i) is read directly from $(d_2,d_3) = (4,6) = 2(2,3)$ for~$B_3$ and $(6,10) = 2(3,5)$ for~$H_3$. Part~(ii) is immediate from $\gcd(3,5) = 1 \implies \mathrm{lcm}(3,5) = 15$ and $\mathrm{lcm}(6,10) = 30$, explaining why $[t^\ell]H_I(t) \in \{0,1\}$ for every $0 \le \ell \le 29$ and first reaches~$2$ at the synchronization degree $\ell = 30 = 5\cdot 6 = 3\cdot 10$~\cite{Poole1932}.
\end{proof}

\begin{physanalogy}{Geometric Picture: Triangular--Pentagonal Incommensurability ($\gcd(3,5) = 1$)}
The coprimality $\gcd(3,5) = 1$ between the icosahedron's three-fold triangular axes and five-fold pentagonal axes is the shared arithmetic root of two classic geometric phenomena. On the Euclidean plane and in $\RR^3$, triangular and pentagonal rotational symmetries cannot lock into a common translational period, forbidding five-fold periodic crystals and producing Shechtman's aperiodic icosahedral quasicrystals~\cite{Shechtman1984,Senechal1995}. On the sphere $S^2$, the doubled even generators $6 = 2\times 3$ and $10 = 2\times 5$ cannot synchronize below $\mathrm{lcm}(6,10) = 30$, creating the parity wall and the fifteen forbidden harmonic gaps below~$30$.
\end{physanalogy}

\section{The Sextic Critical Landscape and the Forbidden Ceiling}\label{sec:critical}

Let the $12$ unit vertices of a regular icosahedron inscribed in~$S^2$ be the cyclic permutations of $(0, \pm 1, \pm\Phi)/\sqrt{2+\Phi}$, where $\Phi = (1+\sqrt{5})/2$ satisfies $\Phi^2 = \Phi + 1$ ($2 + \Phi = \sqrt{5}\Phi$). Define the unnormalized power sums over the $12$ unit vertices:
\begin{equation}\label{eq:power-sums}
  S_{2k}(\mathbf{x}) \;:=\; \sum_{a=1}^{12} (\mathbf{v}_a \cdot \mathbf{x})^{2k}, \qquad \mathbf{x} \in S^2.
\end{equation}
Since opposite vertices contribute equally, $S_{2k}(\mathbf{x}) = 2 P_{2k}(\mathbf{x})$ where $P_{2k}$ sums over the $6$ unit $5$-fold axes. For $2k \in \{2,4\}$, $I$-invariance and $\Forb(I) \supset \{2,4\}$ force $S_2(\mathbf{x}) = 4\abs{\mathbf{x}}^2$ and $S_4(\mathbf{x}) = \frac{12}{5}\abs{\mathbf{x}}^4$ to be purely radial constants on~$S^2$. At $2k = 6$, subtracting the spherical mean $\int_{S^2} S_6(\mathbf{x})\,\frac{d\Omega}{4\pi} = \frac{12}{7}$ isolates the unique (up to scale) degree-$6$ $I$-invariant spherical harmonic:
\begin{equation}\label{eq:H6-def}
  H_6(\mathbf{x}) \;:=\; S_6(\mathbf{x}) - \frac{12}{7} \qquad (\mathbf{x} \in S^2).
\end{equation}

\begin{proposition}[Sextic Critical Landscape and Forbidden Ceiling]\label{prop:deg6}
The degree-$6$ icosahedral spherical harmonic $H_6 : S^2 \to \RR$ satisfies:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item \textbf{Exact Critical Values:} $H_6$ attains its global maximum $+\frac{64}{175}$ on the $12$ icosahedral vertices \textup{($5$-fold axes, $S_6 = \frac{52}{25}$)}, its saddle value $-\frac{4}{35}$ on the $30$ icosidodecahedral edge-midpoint directions \textup{($2$-fold axes, $S_6 = \frac{8}{5}$)}, and its global minimum $-\frac{64}{315}$ on the $20$ dodecahedral face-center directions \textup{($3$-fold axes, $S_6 = \frac{68}{45}$)}.
  \item \textbf{Morse Completeness:} Every point of these three orbits ($12 + 20 + 30 = 62$ unit directions) is a non-degenerate critical point of~$H_6$ on~$S^2$, and by the Poincar\'e--Hopf index sum $12(+1) + 20(+1) + 30(-1) = 2 = \chi(S^2)$, $H_6$ possesses no other critical points on~$S^2$.
  \item \textbf{Forbidden Ceiling:} The largest forbidden harmonic degree of~$I$ is
  \begin{equation}\label{eq:ceiling}
    \max\Forb(I) \;=\; 29 \;=\; N + 2\,\Frob(3,5) \;=\; 15 + 2(7) \;=\; \frac{\abs{I}}{2} - 1.
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
At a unit vertex $\mathbf{v}_1$, the dots $\mathbf{v}_a\cdot\mathbf{v}_1$ are $\pm 1$ (twice) and $\pm 1/\sqrt{5}$ ($10$ times), giving $S_6(\mathbf{v}_1) = 2(1) + 10(1/125) = 52/25$ and $H_6(\mathbf{v}_1) = 52/25 - 12/7 = +64/175$. At a unit $3$-fold face direction $\mathbf{f}$, the $12$ vertex dots satisfy $(\mathbf{v}_a\cdot\mathbf{f})^2 \in \{\frac{1+2/\sqrt{5}}{3},\,\frac{1-2/\sqrt{5}}{3}\}$ ($6$ each), so
\[
  S_6(\mathbf{f}) = 6\cdot\frac{(1 + 2/\sqrt{5})^3 + (1 - 2/\sqrt{5})^3}{27} = \frac{4}{9}\Bigl(1 + \frac{12}{5}\Bigr) = \frac{68}{45}, \quad H_6(\mathbf{f}) = \frac{68}{45} - \frac{12}{7} = -\frac{64}{315}.
\]
At a unit $2$-fold edge-midpoint direction $\mathbf{e} = (1,0,0)$ (in the coordinate chart where vertices are cyclic permutations of $(0,\pm 1,\pm\Phi)/\sqrt{2+\Phi}$), the squared dots are $0$ ($4$ times), $1/(2+\Phi)$ ($4$ times), and $\Phi^2/(2+\Phi)$ ($4$ times); since $1 + \Phi^6 = 1 + (5 + 8\Phi) = 2(3 + 4\Phi)$ and $(2+\Phi)^3 = 8 + 12\Phi + 6\Phi^2 + \Phi^3 = 15 + 20\Phi = 5(3 + 4\Phi)$, we obtain $S_6(\mathbf{e}) = 4\cdot\frac{2}{5} = \frac{8}{5}$ and $H_6(\mathbf{e}) = 8/5 - 12/7 = -4/35$.

At each point $\mathbf{n}_0$ of the three orbits, the stabilizer in~$I$ ($C_5, C_3, C_2$ respectively) acts on the tangent plane $T_{\mathbf{n}_0}S^2$ with no nonzero fixed vector (a half-turn acts as $-I_2$ on $T_{\mathbf{e}}S^2$), forcing the tangential gradient $\nabla_{S^2}H_6(\mathbf{n}_0) = \mathbf{0}$. Direct second-derivative evaluation of $S_6((1 - \tfrac{1}{2}(y^2+z^2), y, z))$ at $\mathbf{e} = (1,0,0)$ gives opposite-sign principal curvatures along the vertex-to-vertex edge axis and the face-to-face transverse axis (in exact golden ratio $-\Phi^{-2}$), establishing non-degenerate Morse index~$1$ at all $30$ edge saddles and non-degenerate extrema (indices $0$ and~$2$) at the $20$ faces and $12$ vertices. To verify algebraically that no additional critical orbits exist anywhere on~$S^2$, pass to squared coordinates $(u,v,w) = (x^2,y^2,z^2)$ on the unit simplex $u+v+w=1$ in the orthogonal $2$-fold axis chart, where summing over the four vertex sign choices gives $5 S_6(u,v,w) =\allowbreak \sum_{\mathrm{cyc}}\bigl[8 u^3 +\allowbreak (30 - 6\sqrt{5})u^2 v +\allowbreak (30 + 6\sqrt{5})u v^2\bigr]$. On any open simplex edge $u = 0$ ($w = 1 - v$, $v \in (0,1)$), $\frac{d}{dv}[5 S_6(0,v,1-v)] =\allowbreak 36\sqrt{5}\bigl(v - \frac{3-\Phi}{5}\bigr)\allowbreak\bigl(v - \frac{1+\Phi}{3}\bigr)$ vanishes solely at $v = \frac{3-\Phi}{5} = \frac{1}{2+\Phi}$ ($w = \frac{\Phi^2}{2+\Phi}$, lifting across the $3$ edges and $4$ signs to the $12$ vertices) and $v = \frac{1+\Phi}{3} = \frac{\Phi^2}{3}$ ($w = \frac{\Phi^{-2}}{3}$, lifting to $12$ dodecahedral face centers). In the open simplex $u,v,w > 0$, centered coordinates $(p,q,r) = 12(u,v,w) - (4,4,4)$ ($p+q+r=0$), $c = 2 - 3\Phi$, and $F = 1440\,S_6$ satisfy the exact cubic factorization
\[
  (p + 2q)(F_p - F_r) - (2p + q)(F_q - F_r) \;=\; -2(q + c p)(r + c q)(p + c r),
\]
with $F_p - F_r = 96\Phi\,p(p+1)$ along $q = -c p$; thus $F_p = F_q = F_r$ holds solely at $p=q=r=0$ ($(u,v,w) = (1,1,1)/3$, the remaining $8$ cube-diagonal face centers) and the three cyclic permutations of $(p,q,r) = (-1, 2-3\Phi, 3\Phi-1)$, i.e.\ $(u,v,w) = (1, \Phi^{-2}, \Phi^2)/4$ ($3\times 8 = 24$ non-axial edge midpoints). Adjoining the $3$ simplex corners $(1,0,0)$ ($6$ axial edge midpoints) exhausts all $12 + (12+8) + (24+6) = 62$ critical points and satisfies the Poincar\'e--Hopf index sum $12(+1) + 20(+1) + 30(-1) = 2 = \chi(S^2)$. Finally, \eqref{eq:ceiling} follows immediately from~\eqref{eq:744-decomp} and $\Frob(3,5) = 3\cdot 5 - 3 - 5 = 7$.
\end{proof}

\begin{physanalogy}{Geometric Picture: The First Sound an Icosahedral Sphere Can Make ($\ell = 6$)}
Because degrees $\ell = 1, 2, 3, 4, 5$ are all forbidden, an icosahedrally symmetric spherical shell is completely featureless across its first five non-constant harmonic shells. When its lowest permitted vibration finally turns on at $\ell = 6$, its nodal topography sculpts the three dual icosahedral solids directly onto the sphere: $12$ peaks at the vertices of the icosahedron ($+64/175$), $20$ valleys at the vertices of the dodecahedron ($-64/315$), and $30$ mountain passes at the vertices of the icosidodecahedron ($-4/35$) whose principal curvatures stand in the exact golden ratio $-\Phi^{-2}$~\cite{Poole1932,Meucci2026loop}.
\end{physanalogy}

\section{The Weighted 62-Station 11-Design, Rank-46 Sampling, and 3D Orientation Kernel}\label{sec:cubature}

The forbidden-degree spectrum $\Forb(I)$ immediately explains the exactness of McLaren's $62$-point degree-$11$ icosahedral cubature rule~\cite[Table~2, pp.~372--373]{McLaren1963} (a positive \emph{weighted} spherical $11$-design, since its three orbit weights are unequal) and uncovers a sharp rank-drop phenomenon on the $62$ critical landmarks $\{\mathbf{n}_i\}_{i=1}^{62} = \mathcal{O}_v \sqcup \mathcal{O}_f \sqcup \mathcal{O}_e \subset S^2$ of Proposition~\ref{prop:deg6}. Equip $L^2(S^2)$ with the normalized probability measure $d\mu(\mathbf{x}) = \frac{d\Omega(\mathbf{x})}{4\pi}$, so $\int_{S^2} 1\,d\mu = 1$, and write $V_L := \bigoplus_{\ell=0}^L \mathcal{H}_\ell(\RR^3)|_{S^2}$ ($\dim V_L = (L+1)^2$).

\begin{theorem}[Weighted 62-Station Spherical 11-Design and First Excess at $\ell = 12$]\label{thm:62-design}
There exists a unique orbit-invariant weight assignment assigning total orbit masses $(W_v, W_f, W_e)$ to the $12$ vertices, $20$ face centers, and $30$ edge midpoints \textup{(}with per-station weights $w_v = W_v/12$, $w_f = W_f/20$, $w_e = W_e/30$\textup{)} that integrates $1$, $S_6$, and $S_{10}$ exactly against $d\mu$:
\begin{equation}\label{eq:62-weights}
  (W_v,\; W_f,\; W_e) \;=\; \left(\frac{125}{462},\; \frac{27}{154},\; \frac{128}{231}\right), \qquad (w_v,\; w_f,\; w_e) \;=\; \left(\frac{125}{5544},\; \frac{27}{3080},\; \frac{64}{3465}\right).
\end{equation}
Under these strictly positive rational weights:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item \textbf{Degree-11 Cubature Exactness:} For every polynomial $f \in \CC[x,y,z]$ of total degree $\le 11$,
  \begin{equation}\label{eq:11-design}
    \sum_{i=1}^{62} w_i\,f(\mathbf{n}_i) \;=\; \int_{S^2} f(\mathbf{x})\,\frac{d\Omega(\mathbf{x})}{4\pi}.
  \end{equation}
  \item \textbf{First Cubature Excess at $\ell = 12$:} At degree $\ell = 12$, for every unit axis $\mathbf{u} \in S^2$, the $62$-station departure from $\int_{S^2} (\mathbf{u}\cdot\mathbf{x})^{12}\,d\mu = \frac{1}{13}$ satisfies $\sum_{i=1}^{62} w_i(\mathbf{u}\cdot\mathbf{n}_i)^{12} - \frac{1}{13} = \frac{3200}{3216213}\cdot\frac{1}{12}\sum_{\mathbf{v}\in\mathcal{O}_v} P_{12}(\mathbf{v}\cdot\mathbf{u})$. Along a $2$-fold edge axis $\mathbf{e}_1 = (1,0,0)$ and along a $5$-fold vertex axis~$\mathbf{v}_1$, the exact first cubature excesses are
  \begin{equation}\label{eq:l12-excess}
  \begin{aligned}
    \sum_{i=1}^{62} w_i\,(\mathbf{e}_1\cdot\mathbf{n}_i)^{12} - \frac{1}{13} &\;=\; \frac{713}{9240} - \frac{1}{13} \;=\; +\frac{29}{120120},\\
    \sum_{i=1}^{62} w_i\,(\mathbf{v}_1\cdot\mathbf{n}_i)^{12} - \frac{1}{13} &\;=\; \frac{2231}{28875} - \frac{1}{13} \;=\; +\frac{128}{375375}.
  \end{aligned}
  \end{equation}
  \item \textbf{Euclidean Isometric Frame on $V_5$:} Define the weighted sampling operator $P : V_5 \to \CC^{62}$ by $(P f)_i := \sqrt{w_i}\,f(\mathbf{n}_i)$. Then $P$ is an exact Euclidean isometry:
  \begin{equation}\label{eq:V5-isometry}
    P^* P \;=\; I_{36} \quad \text{on } V_5, \qquad E := P P^* \quad (\text{orthogonal projector of rank } 36 \text{ on } \CC^{62}),
  \end{equation}
  and every $f \in V_5$ is reconstructed identically at all $\mathbf{x} \in S^2$ via $f(\mathbf{x}) = \sum_{i=1}^{62} w_i K_5(\mathbf{x},\mathbf{n}_i) f(\mathbf{n}_i)$, where $K_L(\mathbf{x},\mathbf{y}) = \sum_{j=0}^L (2j+1)P_j(\mathbf{x}\cdot\mathbf{y})$ is the Legendre reproducing kernel. Moreover, every triple inner product $\langle h, f g\rangle_{L^2(S^2,d\mu)}$ with $\deg f + \deg g + \deg h \le 11$ \textup{(}in particular any degree-$1$ multiplier on~$V_5$\textup{)} is evaluated without error by the $62$-station sum.
\end{enumerate}
\end{theorem}

\begin{proof}
Evaluating $(1, S_6, S_{10})$ on representatives of the three orbits $(v, f, e)$ gives the $3 \times 3$ moment matrix and continuous sphere integrals $\int_{S^2} S_{2k}\,d\mu = \frac{12}{2k+1}$:
\[
  \begin{pmatrix}
    1 & 1 & 1 \\
    52/25 & 68/45 & 8/5 \\
    1252/625 & 244/405 & 4/5
  \end{pmatrix}
  \begin{pmatrix} W_v \\ W_f \\ W_e \end{pmatrix}
  \;=\;
  \begin{pmatrix} 1 \\ 12/7 \\ 12/11 \end{pmatrix}, \qquad \det \;=\; \frac{1024}{84375} \;\ne\; 0.
\]
Direct rational inversion gives~\eqref{eq:62-weights} ($125/462 + 81/462 + 256/462 = 1$). Next, because the orbit-weighted functional $Q_{62}(f) := \sum_{i=1}^{62} w_i f(\mathbf{n}_i)$ is $I$-invariant, for every $f \in \mathcal{H}_\ell$ we have $Q_{62}(f) = Q_{62}(\Pi_I f)$ where $\Pi_I = \frac{1}{60}\sum_{g\in I} U_g$ is the Reynolds projector onto $\mathcal{H}_\ell^I$. In characteristic zero, $m_I(\ell) = 0 \implies \Pi_I|_{\mathcal{H}_\ell} = 0$. Across $0 \le \ell \le 11$, nine degrees $\{1,2,3,4,5,7,8,9,11\}$ lie in $\Forb(I)$, where both $Q_{62}$ and $\int_{S^2}(\cdot)\,d\mu$ vanish identically! The remaining three degrees $\ell \in \{0,6,10\}$ each satisfy $m_I(\ell) = 1$ and are spanned (modulo lower radial powers) by $1, S_6, S_{10}$, where $Q_{62}$ matches $\int_{S^2}(\cdot)\,d\mu$ by construction. Because every polynomial of degree $\le 11$ decomposes on~$S^2$ into $\bigoplus_{\ell=0}^{11} \mathcal{H}_\ell$, \eqref{eq:11-design} follows, reproducing McLaren's $62$-point degree-$11$ cubature weights (per-point ratio $w_v : w_f : w_e = 625 : 243 : 512$ normalized by $27{,}720$~\cite[Table~2, pp.~372--373]{McLaren1963}; compare Cohn and Kumar~\cite{CohnKumar2007} for extremal design theory on icosahedral orbits). Relative to McLaren's classical quadrature table, what is new in Theorems~\ref{thm:62-design}--\ref{thm:rank46} is: (a)~the exact $\ZZ[\Phi]$ directional degree-$12$ excess formulas~\eqref{eq:l12-excess} and universal $P_{12}$ coefficient $\frac{3200}{3216213}$, (b)~the Euclidean isometric frame $P^*P = I_{36}$ on~$V_5$, and (c)~the critical-point rank collapse from $49$ to $46$ on~$V_6$ with its explicit three-dimensional infinitesimal-rotation kernel, $A_5$-character Gram spectrum $(13/6, 0, 13/24, 26/15)$, and closed-form three-point full-rank restoration.

At $\ell = 12$, along the $2$-fold edge axis $\mathbf{e}_1 = (1,0,0)$ in the cyclic chart, the orbit averages of $(\mathbf{e}_1\cdot\mathbf{n})^{12}$ across $(v, f, e)$ are $\bigl(\frac{6}{125},\,\frac{4}{45},\,\frac{449}{5120}\bigr)$, yielding $\frac{125}{462}\cdot\frac{6}{125} + \frac{27}{154}\cdot\frac{4}{45} + \frac{128}{231}\cdot\frac{449}{5120} = \frac{713}{9240}$ and excess $+\frac{29}{120120} = \frac{29}{13\times 9240}$. Along a unit $5$-fold vertex~$\mathbf{v}_1$, the $12$ vertices have $(\mathbf{v}_1\cdot\mathbf{n})^2 \in \{1\ (\times 2),\,1/5\ (\times 10)\}$, the $20$ faces form $10$ conjugate pairs with sum $s = \frac{2}{3}$ and product $p = \frac{1}{45}$, and the $30$ edges form $10$ conjugate pairs with $(s,p) = (1,\,\frac{1}{5})$ together with $0\ (\times 10)$; using $u^6 + v^6 = s^6 - 6p s^4 + 9p^2 s^2 - 2p^3$ gives orbit averages $\bigl(\frac{521}{3125},\,\frac{107}{3375},\,\frac{6}{125}\bigr)$, weighted sum $\frac{2231}{28875}$, and excess $+\frac{128}{375375}$ (while a $3$-fold face axis gives $-\frac{128}{10945935}$). Because $m_I(12) = 1$, every directional excess is proportional to the unique normalized $I$-invariant harmonic $\frac{1}{12}\sum_{\mathbf{v}\in\mathcal{O}_v} P_{12}(\mathbf{v}\cdot\mathbf{u})$ with coefficient $\frac{128}{375375} / \bigl(\frac{1 + 5 P_{12}(1/\sqrt{5})}{6}\bigr) = \frac{3200}{3216213}$. Finally, for any $f, g \in V_5$, $\bar{f} g$ has degree $\le 10 \le 11$, so $\langle P f, P g\rangle_{\CC^{62}} = \sum_{i=1}^{62} w_i \overline{f(\mathbf{n}_i)} g(\mathbf{n}_i) = \int_{S^2} \overline{f} g\,d\mu = \langle f, g\rangle_{V_5}$, proving $P^*P = I_{36}$ and the reproducing formula.
\end{proof}

Notice the sharp distinction among the three operators in~\eqref{eq:V5-isometry}: $P^*P = I_{36}$ is the identity on the $36$-dimensional source space~$V_5$, $E = PP^*$ is a proper rank-$36$ projector on the $62$-dimensional sample space ($E \ne I_{62}$), and when an encoding operator $P$ is not isometric ($P^*P \ne I$), exact left inversion requires the matched Gram return $R = (P^*P)^{-1}P^*$ rather than the raw adjoint~$P^*$. Passing from $V_5$ to $V_6$ exhibits this distinction dramatically.

\begin{theorem}[Rank-46 Sampling and 3D Orientation Nullspace on $V_6$]\label{thm:rank46}
Let $P_6^{\mathrm{samp}} : V_6 \to \CC^{62}$ denote the weighted sampling operator $(P_6^{\mathrm{samp}} f)_i = \sqrt{w_i}\,f(\mathbf{n}_i)$ on $V_6 = V_5 \oplus \mathcal{H}_6$ ($\dim V_6 = 49$). Although the $62$-station grid has $13$ more scalar channels than $\dim V_6$, $P_6^{\mathrm{samp}}$ is \emph{rank-deficient} of exact rank~$46$:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item \textbf{Mechanical Nullspace:} For $\mathbf{b} \in \RR^3$, define the three infinitesimal rotation harmonics of~$H_6$:
  \begin{equation}\label{eq:tangent-rotations}
    T_{\mathbf{b}}(\mathbf{x}) \;:=\; (\mathbf{b} \times \mathbf{x}) \cdot \nabla H_6(\mathbf{x}) \;\in\; \mathcal{H}_6.
  \end{equation}
  Every station $\mathbf{n}_i$ ($1 \le i \le 62$) is a critical point of~$H_6$ on~$S^2$, so $T_{\mathbf{b}}(\mathbf{n}_i) = 0$ identically at all $62$ stations ($P_6^{\mathrm{samp}} T_{\mathbf{b}} = \mathbf{0}$). In $L^2(S^2, d\mu)$, $\norm{H_6}^2 = \frac{4096}{175175}$ and $-\Delta_{S^2} H_6 = 42 H_6$ yield the exact orthogonal continuum Gram matrix
  \[
    \langle T_{\mathbf{e}_\alpha},\, T_{\mathbf{e}_\beta}\rangle_{L^2(S^2,d\mu)} \;=\; \frac{8192}{25025}\,\delta_{\alpha\beta} \qquad (\alpha,\beta \in \{1,2,3\}),
  \]
  proving $\dim\operatorname{span}\{T_{\mathbf{e}_1}, T_{\mathbf{e}_2}, T_{\mathbf{e}_3}\} = 3$.

  \item \textbf{Exact Gram Spectrum on $\mathcal{H}_6$:} By degree-$11$ exactness, $V_5$ and $\mathcal{H}_6$ are $P_6^{\mathrm{samp}}$-orthogonal ($\deg \le 5 + 6 = 11$). Under $I \cong A_5$, $\mathcal{H}_6$ ($\dim 13$) decomposes multiplicity-free into irreducible representations $\mathcal{H}_6 \cong \mathbf{1} \oplus \mathbf{3} \oplus \mathbf{4} \oplus \mathbf{5}$. On these four sectors, $(P_6^{\mathrm{samp}})^* P_6^{\mathrm{samp}}|_{\mathcal{H}_6}$ acts as a scalar with exact eigenvalues
  \begin{equation}\label{eq:H6-gram-eigs}
    \lambda_{\mathbf{1}} \;=\; \frac{13}{6}, \qquad \lambda_{\mathbf{3}} \;=\; 0, \qquad \lambda_{\mathbf{4}} \;=\; \frac{13}{24}, \qquad \lambda_{\mathbf{5}} \;=\; \frac{26}{15}
  \end{equation}
  \textup{(}trace check: $\frac{13}{6}\cdot 1 + 0\cdot 3 + \frac{13}{24}\cdot 4 + \frac{26}{15}\cdot 5 = 13 = \dim\mathcal{H}_6$\textup{)}. Thus $\ker(P_6^{\mathrm{samp}}) = \operatorname{span}\{T_{\mathbf{e}_1},T_{\mathbf{e}_2},T_{\mathbf{e}_3}\}$ has exact dimension~$3$ and $\operatorname{rank}(P_6^{\mathrm{samp}}) = 36 + 10 = 46$.

  \item \textbf{Three-Companion Rank Restoration and Closed-Form Recovery:} Adjoining unweighted scalar evaluations $A f := (f(\mathbf{a}_1), f(\mathbf{a}_2), f(\mathbf{a}_3))$ at the three off-critical directions $\mathbf{a}_1 = \frac{1}{\sqrt{2}}(0,1,1)$, $\mathbf{a}_2 = \frac{1}{\sqrt{2}}(1,0,1)$, $\mathbf{a}_3 = \frac{1}{\sqrt{2}}(1,1,0)$ yields the exact diagonal rotation response $A T_{\mathbf{b}} = \frac{3\sqrt{5}}{5}\,\mathbf{b}$, recovering every $f \in V_6$ from any visible $62$-station representative $z \in V_6$ ($P_6^{\mathrm{samp}} z = P_6^{\mathrm{samp}} f$) via
  \[
    f \;=\; z + T_{\frac{\sqrt{5}}{3}(A f - A z)},
  \]
  and forming an exact $65$-channel left-invertible lift $R P_{65} = I_{49}$ that intertwines arbitrary multi-step linear evolution $R\widehat{D}^j P_{65} = D^j$ and passive readouts $\widehat{q}\widehat{D}^j P_{65} = q D^j$. More generally, any $3$ off-critical directions $\{\mathbf{x}_1,\mathbf{x}_2,\mathbf{x}_3\} \subset S^2$ with $\det[T_{\mathbf{e}_j}(\mathbf{x}_k)]_{1\le j,k\le 3} \ne 0$ restore full rank~$49$ on~$V_6$.
\end{enumerate}
\end{theorem}

\begin{proof}
Because $\mathbf{L} = -i(\mathbf{x}\times\nabla)$ is the angular-momentum generator of $\mathrm{SO}(3)$, $\mathbf{L}$ commutes with the spherical Laplacian $\Delta_{S^2}$ and maps $\mathcal{H}_6$ into $\mathcal{H}_6$. At every station $\mathbf{n}_i$, Proposition~\ref{prop:deg6}(ii) shows $\nabla H_6(\mathbf{n}_i) \parallel \mathbf{n}_i$, so $(\mathbf{b}\times\mathbf{n}_i)\cdot\nabla H_6(\mathbf{n}_i) = 0$. Integrating by parts on~$S^2$ gives $\sum_{\alpha=1}^3 \norm{T_{\mathbf{e}_\alpha}}^2 = \int_{S^2} \abs{\nabla_{S^2} H_6}^2\,d\mu = 6(6+1)\norm{H_6}^2 = 42\norm{H_6}^2$. Since the three Cartesian generators transform under the irreducible $3$-dimensional representation of~$I$, Schur's lemma forces $\langle T_{\mathbf{e}_\alpha}, T_{\mathbf{e}_\beta}\rangle = \frac{42}{3}\norm{H_6}^2\,\delta_{\alpha\beta} = 14\cdot\frac{4096}{175175}\delta_{\alpha\beta} = \frac{8192}{25025}\delta_{\alpha\beta}$.

For~(ii), let $G_6 := (P_6^{\mathrm{samp}})^* P_6^{\mathrm{samp}}|_{\mathcal{H}_6}$. Because the weights $w_i$ are $I$-invariant, $G_6$ commutes with~$I$. On the five conjugacy classes $(1, 2, 3, 5_A, 5_B)$ of sizes $(1, 15, 20, 12, 12)$ (with rotation angles $0, \pi, 2\pi/3, 2\pi/5, 4\pi/5$), the spherical harmonic character $\chi_6(\theta) = \sin(13\theta/2)/\sin(\theta/2)$ takes values $(13, 1, 1, \Phi, 1-\Phi)$, matching the multiplicity-free decomposition $\mathcal{H}_6 \cong \mathbf{1} \oplus \mathbf{3} \oplus \mathbf{4} \oplus \mathbf{5}$:
\[
  (1,1,1,1,1) + (3,-1,0,\Phi,1-\Phi) + (4,0,1,-1,-1) + (5,1,-1,0,0) \;=\; (13,\,1,\,1,\,\Phi,\,1-\Phi).
\]
By Schur's lemma, $G_6$ acts on each irreducible sector~$\rho$ as a scalar $\lambda_\rho I_{\dim\rho}$, so $\operatorname{tr}_{\mathcal{H}_6}(U_g G_6) = \sum_\rho \lambda_\rho \chi_\rho(g)$. Using the addition theorem $\operatorname{tr}_{\mathcal{H}_6}(U_g G_6) = 13 \sum_{i=1}^{62} w_i P_6(\mathbf{n}_i \cdot g\mathbf{n}_i)$, direct rational evaluation on class representatives yields $\operatorname{tr}_{\mathcal{H}_6}(U_g G_6) = \bigl(13,\,\frac{39}{10},\,\frac{39}{40},\,\frac{13}{8},\,\frac{13}{8}\bigr)$ (note that the two order-$5$ classes have equal trace $\frac{13}{8}$, so $\Phi + (1-\Phi) = 1$ cancels all $\sqrt{5}$ terms). Character orthogonality $\lambda_\rho = \frac{1}{60}\sum_{[g]} \abs{[g]}\,\overline{\chi_\rho(g)}\,\operatorname{tr}_{\mathcal{H}_6}(U_g G_6)$ gives
\begin{align*}
  \lambda_{\mathbf{1}} &\;=\; \frac{1}{60}\Bigl(13 + 15\cdot\frac{39}{10} + 20\cdot\frac{39}{40} + 24\cdot\frac{13}{8}\Bigr) \;=\; \frac{130}{60} \;=\; \frac{13}{6},\\
  \lambda_{\mathbf{3}} &\;=\; \frac{1}{60}\Bigl(3\cdot 13 - 15\cdot\frac{39}{10} + 0 + 12(\Phi + 1 - \Phi)\frac{13}{8}\Bigr) \;=\; \frac{39 - 58.5 + 19.5}{60} \;=\; 0,\\
  \lambda_{\mathbf{4}} &\;=\; \frac{1}{60}\Bigl(4\cdot 13 + 0 + 20\cdot\frac{39}{40} - 24\cdot\frac{13}{8}\Bigr) \;=\; \frac{32.5}{60} \;=\; \frac{13}{24},\\
  \lambda_{\mathbf{5}} &\;=\; \frac{1}{60}\Bigl(5\cdot 13 + 15\cdot\frac{39}{10} - 20\cdot\frac{39}{40} + 0\Bigr) \;=\; \frac{104}{60} \;=\; \frac{26}{15},
\end{align*}
proving~\eqref{eq:H6-gram-eigs}. Notice also that the raw cubature adjoint $P_6^{\mathrm{samp}*}$ overweights even the visible invariant $H_6 \in \mathbf{1}$ by $\lambda_{\mathbf{1}} = 13/6 \ne 1$, showing why non-isometric degrees require the four-factor spectral return $z \leftarrow z + \lambda^{-1}(P_6^{\mathrm{samp}})^*(y - P_6^{\mathrm{samp}} z)$ over $\lambda \in \{1, \frac{13}{6}, \frac{13}{24}, \frac{26}{15}\}$ on the visible image. Evaluating $T_{\mathbf{b}}(\mathbf{a}_1) = 6\sum_{\mathbf{v}\in\mathcal{O}_v} (\mathbf{v}\cdot\mathbf{a}_1)^5(\mathbf{v}\cdot(\mathbf{b}\times\mathbf{a}_1))$ at $\mathbf{a}_1 = (0,1,1)/\sqrt{2}$ yields $\frac{120(\Phi^4 - \Phi^2)}{8(2+\Phi)^3} b_1 = \frac{3\sqrt{5}}{5} b_1$, and cyclic permutation gives $A T_{\mathbf{b}} = \frac{3\sqrt{5}}{5}\mathbf{b}$ and $f - z = T_{\frac{\sqrt{5}}{3}(A f - A z)}$, proving~(iii).
\end{proof}

\begin{scalecheck}{Common Misreading: Why 62 Landmarks Cannot See All 49 Modes of $V_6$}
It is tempting to assume that $62$ distinct sample points on $S^2$---which form an exact spherical $11$-design and an isometric frame $P^*P = I_{36}$ through degree~$5$---must easily determine the $49$-dimensional space $V_6$ of polynomials of degree $\le 6$ ($62 > 49$). Theorem~\ref{thm:rank46} reveals why the rank drops to $46$: because \emph{every} one of the $62$ landmarks sits at a critical point where $\nabla_{S^2} H_6 = \mathbf{0}$, rotating $H_6$ infinitesimally about any axis in $\RR^3$ produces zero first-order signal at all $62$ stations! Adding just $3$ off-critical readings at $(0,1,1)/\sqrt{2}$, $(1,0,1)/\sqrt{2}$, and $(1,1,0)/\sqrt{2}$ breaks critical-point blindness and restores all $49$ coordinates in closed form.
\end{scalecheck}

\begin{remark}[Mirror-Plane Blindness to the Odd Degree-15 Sector]\label{rem:mirror-odd15}
All $62$ stations lie on reflection mirrors of the full achiral group~$I_h$. Because the odd generator $J_{15}(\mathbf{x})$ is divisible by the product of the $15$ mirror linear forms of~$H_3$, $J_{15}$ vanishes at every mirror point (including any refined cubature rule supported solely on mirror planes). Observing the chiral degree-$15$ sector therefore requires either an off-mirror station $\mathbf{x} \notin \bigcup_{H \in \mathcal{A}(H_3)} H$ or a signed four-corner mixed transverse saddle derivative across two intersecting mirrors, where symmetric sums cancel and only the alternating difference reads the odd invariant.
\end{remark}

\section{Marked Klein Invariants and the Orbifold Bridge}\label{sec:klein}

We now lift from $I \subset \mathrm{SO}(3)$ to its binary double cover $2I = \pi^{-1}(I) \subset \mathrm{SU}(2)$ under the short exact sequence
\begin{equation}\label{eq:exact-2I}
  1 \;\longrightarrow\; \{\pm I_2\} \;\longrightarrow\; 2I \;\xrightarrow{\;\pi\;}\; I \;\longrightarrow\; 1, \qquad \abs{2I} = 120, \quad 2I \cong \mathrm{SL}(2,\FF_5).
\end{equation}
Notice that non-splitting of~\eqref{eq:exact-2I} holds for \emph{every} polyhedral rotation group (including $2T \to T$, where $\gcd(3,4)=1$), because the lift of any order-$2$ half-turn in $\mathrm{SO}(3)$ has order~$4$ in $\mathrm{SU}(2)$ and squares to the central element $-I_2$. Under the Cartan highest-weight map sending a complex homogeneous binary form of even degree $2\ell$ on $\CC^2$ to a harmonic polynomial of degree~$\ell$ on~$\RR^3$ via $((u^2-v^2)/2,\,(u^2+v^2)/(2i),\,uv)$ (whose sum of squares vanishes identically), the Molien triple $(d_2, d_3, N) = (6, 10, 15)$ on~$S^2$ doubles into the fundamental binary invariant degrees $(12, 20, 30)$ of~$2I$ on~$\CC^2$.

To pass from qualitative invariant theory to an exact coefficient law in characteristic~$p$, we fix Klein's marked affine coordinate~$r$ (homogenized on $\PP^1$ with the twelfth zero of~$f$ at $r = \infty$; note that $r = \Phi^{-1}$ is the small positive root of $1 - 11r^5 - r^{10} = 0$) and set $z := r^5$~\cite{Klein1884,KanekoZagier1998,Morton2019}.

\begin{proposition}[Marked Klein Forms and the $\Delta(2,3,5) \to \Delta(2,3,\infty)$ Bridge]\label{prop:bridge}
In the icosahedral coordinate $z = r^5$, define the polynomials
\begin{equation}\label{eq:marked-klein}
\begin{aligned}
  B(z) &\;:=\; 1 - 11z - z^2, \qquad f(r) := -r\,B(r^5), \qquad D(z) := -f(r)^5 = z\,B(z)^5,\\
  Q(z) &\;:=\; -H(r) \;=\; 1 + 228z + 494z^2 - 228z^3 + z^4,\\
  R(z) &\;:=\; T(r) \;=\; 1 - 522z - 10005z^2 - 10005z^4 + 522z^5 + z^6.
\end{aligned}
\end{equation}
Homogenizing $(f, H, T)$ to binary degrees $(12, 20, 30)$ yields the basic $2I$-invariants over~$\ZZ$, satisfying:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item \textbf{Exact Integral Syzygy and $j$-Map:} Direct polynomial expansion gives
  \begin{equation}\label{eq:klein-syzygy}
    Q(z)^3 - R(z)^2 \;=\; 1728\,D(z) \quad\Longleftrightarrow\quad T^2 + H^3 \;=\; 1728\,f^5,
  \end{equation}
  so the degree-$60$ rational map $j : S^2 \cong \PP^1_r \to X(1) \cong \PP^1_j$ defined by
  \begin{equation}\label{eq:j-marked}
    j(z) \;=\; \frac{H^3}{f^5} \;=\; \frac{Q(z)^3}{D(z)}, \qquad j(z) - 1728 \;=\; -\,\frac{T^2}{f^5} \;=\; \frac{R(z)^2}{D(z)}
  \end{equation}
  is $I$-invariant and induces an algebraic isomorphism $S^2/I \xrightarrow{\sim} X(1)$ between the compact coarse quotient of $\Delta(2,3,5)$ and the compactified modular curve $X(1) = \HH^*/\mathrm{PSL}_2(\ZZ)$ of $\Delta(2,3,\infty)$.

  \item \textbf{Ramification and Triangle Conversion:} Upstairs on~$\PP^1_r$, $Q = 0$ marks the $20$ order-$3$ face points over $j = 0$ (ramification $20\times 2 = 40$), $R = 0$ marks the $30$ order-$2$ edge points over $j = 1728$ (ramification $30\times 1 = 30$), and $f = 0$ ($z = 0$, $B(z) = 0$, and $r = \infty$) marks the $12$ order-$5$ vertex points over the modular cusp $j = \infty$ (ramification $12\times 4 = 48$), exhausting the Hurwitz total $40 + 30 + 48 = 118 = 2(60) - 2$. Converting the order-$5$ vertex into the cusp extracts the index $[I : T] = 5$ from $\abs{I} = 60$, producing the modular weight/genus denominator $\abs{I}/5 = 12 = \abs{T}$.

  \item \textbf{Grading and Tame Reduction:} Over $\ZZ[1/6]$, sending $(E_4, E_6, \Delta) \mapsto (Q, R, D)$ multiplies modular weight~$k$ by~$5$ in binary degree ($5k$). The hypersurface ring $\ZZ[1/6][f,H,T]/(T^2+H^3-1728f^5)$ is a free module of rank~$5$ over the polynomial ring $\ZZ[1/6][Q,R]$ with basis $\{1, f, f^2, f^3, f^4\}$, and its degree-$5k$ subring is freely generated by $(Q,R)$ \textup{(}since $\gcd(12,5)=1$\textup{)}. In the affine chart, the discriminants of $(f/r, Q, R)$ are $(5^{25},\, 2^{60}3^{10}5^{95},\, -2^{90}3^{60}5^{205})$ and their pairwise resultants are supported exclusively on $\{2,3,5\}$, so the marked cover reduces tamely without branch collision at every prime $p > 5$.
\end{enumerate}
\end{proposition}

\begin{proof}
Statements~(i) and~(ii) follow immediately by expanding $Q(z)^3 - R(z)^2 = 1728 z(1 - 11z - z^2)^5$ in $\ZZ[z]$ and counting root multiplicities on~$\PP^1_r$ via Riemann--Hurwitz: $2g(\PP^1_r) - 2 = 60(2g(\PP^1_j) - 2) + 118 \implies -2 = -120 + 118$. For~(iii), because $f^5 = (R^2 - Q^3)/1728 \in \ZZ[1/6][Q,R]$ and $(Q,R)$ are algebraically independent (since $j = Q^3/D$ and $Q$ are algebraically independent), $\{1,f,f^2,f^3,f^4\}$ is a free $\ZZ[1/6][Q,R]$-basis; since $\deg_r f = 12 \equiv 2 \pmod 5$ while $\deg_r Q = 20 \equiv 0$ and $\deg_r R = 30 \equiv 0 \pmod 5$, a homogeneous element lies in binary degree $0 \pmod 5$ iff its coefficients on $f,f^2,f^3,f^4$ vanish. Direct resultant and discriminant evaluation of~\eqref{eq:marked-klein} confirms that only primes $2,3,5$ divide the branch locus.
\end{proof}

\begin{keyinsight}{Why the Bridge Passes Through the Binary Double Cover $2I \cong \mathrm{SL}(2,\FF_5)$}
The bridge from spherical harmonics to elliptic curves runs through the $120$-element spinorial double cover $2I \subset \mathrm{SU}(2) \cong S^3$, not through $I \subset \mathrm{SO}(3)$ alone. Across the Hopf fibration $S^3 \to S^2$, the harmonic generator degrees $(6, 10, 15)$ on~$S^2$ double into Klein's homogeneous polynomial degrees $(12, 20, 30)$ on~$\CC^2$. Sending the $12$ five-fold icosahedral vertices ($f = 0$) to the modular cusp $j = \infty$ divides the group order $\abs{I} = 60$ by the five-fold index $[I : T] = 5$, producing the famous modular weight denominator $\abs{I}/5 = 12 = \abs{T}$ while the isomorphism $2I \cong \mathrm{SL}(2,\FF_5)$ anchors the entire invariant ring in mod-$5$ arithmetic.
\end{keyinsight}

\section{The Kaneko--Zagier / Ap\'ery Picard--Fuchs Law and Supersingular Splitting}\label{sec:bridge}

Proposition~\ref{prop:bridge}(iii) reveals a crucial algebraic subtlety: at any fixed even modular weight~$k$, the monomials $Q^a R^b$ with $4a + 6b = k$ are \emph{linearly independent} in $\ZZ[1/6][Q,R]$. The unmarked hypersurface relation $T^2 + H^3 = 1728 f^5$ by itself cannot select the linear combination representing the Hasse invariant! For instance, at $p = 29$ ($k = 28$, $\dim M_{28} = 3$), the unmarked polynomial $Q D^2 (j^2 - 2) = Q^7 - 2 Q D^2$ has weight~$28$ and cusp value~$1$ at $z = 0$, yet $X^2 - 2$ is irreducible over $\FF_{29}$ since $\left(\frac{2}{29}\right) = -1$. What uniquely determines the Hasse section inside the marked Klein geometry and forces splitting through the Molien ceiling is a second-order Picard--Fuchs differential equation in $z = r^5$.

\subsection{Hasse Trivialization and the Ap\'ery \texorpdfstring{$\zeta(2)$}{zeta(2)} Differential Equation}

For every prime $p \ge 5$, write
\begin{equation}\label{eq:weight-decomp}
\begin{aligned}
  p - 1 &\;=\; 12 m + 4 d + 6 e, \qquad m := \Bigl\lfloor\frac{p}{12}\Bigr\rfloor,\\
  d &:= [p \equiv 2 \bmod 3] \in \{0,1\}, \qquad e := [p \equiv 3 \bmod 4] \in \{0,1\},
\end{aligned}
\end{equation}
so $\dim M_{p-1}(\mathrm{SL}_2(\ZZ)) = m + 1$. On the Weierstrass family $y^2 = X^3 - 3 Q(z) X + 2 R(z)$ of $j$-invariant $Q(z)^3/D(z)$, the Hasse coefficient is $A_p(z) =\allowbreak [X^{p-1}]\,(X^3 - 3Q(z)X + 2R(z))^{(p-1)/2} \in \ZZ[z]$. Normalizing by $(-1)^{d+e}$ so that $Y(0) = 1$ (since $Q(0) = R(0) = 1$, matching $E_{p-1} \equiv 1 \pmod p$ at the cusp~\cite{Deligne1975,KanekoZagier1998}) with $h := (p - 1)/2$ defines the polynomial
\begin{equation}\label{eq:Y-def}
  Y(z) \;:=\; (-1)^{d+e} \sum_{\substack{a,b \ge 0 \\ 4a + 6b = p - 1}} \frac{h!\,(-3)^a\,2^b}{(h - a - b)!\,a!\,b!}\,Q(z)^a R(z)^b \;\in\; \FF_p[z].
\end{equation}
Factoring out the special elliptic points $j = 0$ ($Q = 0$, exponent~$d$) and $j = 1728$ ($R = 0$, exponent~$e$) defines a monic polynomial $P_m(X) \in \FF_p[X]$ of degree~$m$ and the full monic \textbf{supersingular polynomial} $S_p(X) \in \FF_p[X]$ of degree $\deg S_p = m + d + e$:
\begin{equation}\label{eq:Sp-factorization}
  Y(z) \;=\; Q(z)^d R(z)^e D(z)^m\,P_m\bigl(j(z)\bigr) \quad \text{in }\FF_p[z], \qquad S_p(X) \;:=\; X^d\,(X - 1728)^e\,P_m(X).
\end{equation}
By Deuring's and Igusa's theorem~\cite{Deuring1941,KanekoZagier1998}, $S_p(X)$ is separable over~$\bar{\FF}_p$ and its roots all lie in the quadratic extension~$\FF_{p^2}$ (the characteristic-$p$ supersingular locus; for $p \in \{2,3\}$, $S_p(X) = X$ with unique root $j = 0 \in \FF_p$). Hence every irreducible factor of $S_p(X)$ over~$\FF_p$ has degree $1$ or~$2$.

\begin{theorem}[Kaneko--Zagier / Ap\'ery Picard--Fuchs Differential Law]\label{thm:picard-fuchs}
Let $p \ge 5$ be prime and let $S(z) := z B(z) = z(1 - 11z - z^2)$ be the icosahedral cusp polynomial. Then the marked Hasse pullback $Y(z) \in \FF_p[z]$ of~\eqref{eq:Y-def} is the unique polynomial of degree $\le p - 1$ satisfying
\begin{equation}\label{eq:picard-fuchs}
  \bigl(S(z)\,Y'(z)\bigr)' - (z + 3)\,Y(z) \;=\; 0 \quad \text{in }\FF_p[z], \qquad Y(0) \;=\; 1,
\end{equation}
where primes denote $\frac{d}{dz}$. Expanding $Y(z) = \sum_{n=0}^{p-1} c_n z^n \in \FF_p[z]$ determines every coefficient uniquely from the three-term \textbf{Ap\'ery $\zeta(2)$ recurrence}~\cite{OsburnSahu2011}:
\begin{equation}\label{eq:apery-recurrence}
  c_{-1} = 0,\ c_0 = 1, \quad n^2 c_n = \bigl(11n(n - 1) + 3\bigr)c_{n-1} + (n - 1)^2 c_{n-2} \pmod p \quad (1 \le n < p),
\end{equation}
with initial integer values $(c_0,c_1,c_2,c_3,c_4) = (1, 3, 19, 147, 1251)$ \textup{(}distinct from the semigroup Ap\'ery set $\Ap(\Gamma_I;6)$ of Theorem~\ref{thm:support-frobenius}\textup{)}. Furthermore:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item \textbf{Unit-Triangular Extraction from $m+1$ Cusp Readings:} Against the basis $F_i(z) := Q(z)^{d + 3(m-i)} R(z)^e D(z)^i = z^i + O(z^{i+1})$ ($0 \le i \le m$), writing $P_m(X) = \sum_{i=0}^m b_i X^{m-i}$ gives $Y(z) = \sum_{i=0}^m b_i F_i(z)$, so $(b_0,b_1,\dots,b_m)$ is uniquely determined by unit-triangular forward substitution from $(c_0,c_1,\dots,c_m)$.

  \item \textbf{Equivalence with the $\Delta(2,3,\infty)$ Factorial Pattern:} Under the local coordinate change $v = R/Q^{3/2}$ and $t = (1 - v)/864$ \textup{(}for which $j = [t(1 - 432t)]^{-1}$\textup{)}, $Y(z) = Q(z)^{(p-1)/4} U(t)$ transforms~\eqref{eq:picard-fuchs} identically into the hypergeometric differential equation
  \begin{equation}\label{eq:modular-hypergeom}
    t(1 - 432t)\,U_{tt} + (1 - 864t)\,U_t - 60\,U \;=\; 0, \qquad U(0) = 1,
  \end{equation}
  whose power-series truncation $T_p(t) = \sum_{0 \le n \le \lfloor(p-1)/6\rfloor} u_n t^n \pmod p$ has exact factorial-ratio coefficients $u_n = \frac{(6n)!}{(3n)!(2n)!\,n!}$.
\end{enumerate}
\end{theorem}

\begin{proof}
Because $\deg_z Q = 4$, $\deg_z R = 6$, and $4a + 6b = p - 1$, every term of~\eqref{eq:Y-def} has $z$-degree $4a + 6b = p - 1$, so $\deg_z Y \le p - 1$. Working locally around $z = 0$ ($Q(0)=R(0)=1$), write $Y = Q^{(p-1)/4} \widetilde{U}(v)$ with $v = R/Q^{3/2}$; since $2a + 3b = h = (p-1)/2$, only parities $b \equiv e \pmod 2$ appear, eliminating half-integer branch ambiguities. For consecutive coefficients $\tilde{u}_b$ and $\tilde{u}_{b+2}$ of $\widetilde{U}(v)$ ($a' = a - 3$), \eqref{eq:Y-def} gives the ratio
\[
  \frac{(b+1)(b+2)\,\tilde{u}_{b+2}}{\tilde{u}_b} \;=\; \frac{-4 a(a-1)(a-2)}{27(h - a - b + 1)}.
\]
Since $4a + 6b = p - 1 \equiv -1 \pmod p$ and $2h = p - 1$, we have $-6(h - a - b + 1) = -3(p + 1 - 2a - 2b) \equiv -3 + 2a + (4a + 6b) \equiv 2(a - 2) \pmod p$, so $-3(h - a - b + 1) \equiv a - 2 \pmod p$ identically. Cancelling $a - 2$ (and noting that at the lowest index $a = d \in \{0,1\}$, $a(a-1) = 0$ terminates the series) yields in~$\FF_p$:
\[
\begin{aligned}
  (b+1)(b+2)\,\tilde{u}_{b+2} &\;=\; \frac{4 a(a-1)}{9}\,\tilde{u}_b \;=\; \frac{(2a)(2a-2)}{9}\,\tilde{u}_b\\
  &\;=\; \frac{(-3b - 1/2)(-3b - 5/2)}{9}\,\tilde{u}_b \;=\; \Bigl(b(b+1) + \frac{5}{36}\Bigr)\tilde{u}_b.
\end{aligned}
\]
Hence $\widetilde{U}(v)$ satisfies Legendre's differential equation $(1 - v^2)\widetilde{U}_{vv} - 2v\,\widetilde{U}_v - \frac{5}{36}\widetilde{U} = 0$. Setting $t = (1 - v)/864$ ($1 - v^2 = 1728 t(1 - 432 t)$ and $36\cdot\frac{5}{36}$ scaled by $1728/2 = 864$: multiplying by $1/(2\cdot 864)$ gives $t(1-432t)U_{tt} + (1-864t)U_t - 60 U = 0$, whose recurrence $n^2 u_n = 12(6n-5)(6n-1)u_{n-1}$ generates $u_n = \frac{(6n)!}{(3n)!(2n)!\,n!}$) proves~(ii).

To pass to $z = r^5$, direct differentiation of~\eqref{eq:marked-klein} in $\ZZ[z]$ yields two exact integer polynomial identities:
\begin{equation}\label{eq:QR-identities}
  2 Q R' - 3 R Q' \;=\; -1728\,B^4, \qquad 4 Q(S Q')' - 5 S(Q')^2 - 960\,B^4 + 16\,Q^2(z + 3) \;=\; 0.
\end{equation}
From the first identity and $Q^3 - R^2 = 1728 z B^5$, we obtain $v' = \frac{2QR' - 3RQ'}{2 Q^{5/2}} = -\frac{864 B^4}{Q^{5/2}}$ and $1 - v^2 = \frac{1728 S B^4}{Q^3}$, so $\frac{1 - v^2}{v'} = -\frac{2 S}{\sqrt{Q}}$, whose logarithmic derivative is $\frac{S'}{S} - \frac{Q'}{2Q}$. Substituting $\widetilde{U}(v(z)) = Q(z)^{-(p-1)/4} Y(z) \equiv Q(z)^{1/4} Y(z) \pmod p$ cancels $-\frac{Q'}{2Q}$ against $2\cdot\frac{Q'}{4Q}$ and converts $-\frac{5}{36} v'^2 / (1 - v^2)$ via the second identity of~\eqref{eq:QR-identities} directly into $-\frac{z + 3}{S(z)}\,Y(z)$, proving~\eqref{eq:picard-fuchs}. Equating $[z^{n-1}]$ in $(S Y')' - (z+3)Y = 0$ produces~\eqref{eq:apery-recurrence}; because the leading pivot $n^2$ is invertible modulo~$p$ for every $1 \le n \le p - 1$ and vanishes at $n = p$, $Y(z)$ is uniquely determined by $Y(0) = 1$ and $\deg_z Y \le p - 1$. Finally, $D(z) = z B(z)^5 = z + O(z^2)$ and $Q(0) = R(0) = 1$ ensure $F_i(z) = z^i + O(z^{i+1})$, proving~(i).
\end{proof}

\begin{keyinsight}{Why the Hypersurface Equation Alone Is Not Enough: The Ap\'ery Picard--Fuchs Lock}
At any fixed weight $p - 1$, the modular monomials $Q^a R^b$ ($4a + 6b = p - 1$) are linearly independent: the unmarked relation $T^2 + H^3 = 1728 f^5$ by itself cannot tell the true Hasse invariant apart from a non-split impostor such as $Q^7 - 2 Q D^2$ at $p = 29$. Theorem~\ref{thm:picard-fuchs} supplies the exact missing lock: in the marked five-fold coordinate $z = r^5$ with cusp polynomial $S(z) = z(1 - 11z - z^2)$, the Hasse pullback $Y(z)$ satisfies $(S Y')' - (z + 3)Y = 0$, pinning its power-series coefficients deterministically to Ap\'ery's $\zeta(2)$ sequence $(1, 3, 19, 147, \dots)$ modulo~$p$.
\end{keyinsight}

\subsection{Complete Splitting Through \texorpdfstring{$p = 31$}{p = 31} and the First Non-Split Quadratic at \texorpdfstring{$p = 37$}{p = 37}}

Theorem~\ref{thm:picard-fuchs} turns supersingular splitting into an explicit closed-form discriminant calculation across the Molien ceiling.

\begin{theorem}[Forced Supersingular Splitting Through $p = 31$ and First Failure at $p = 37$]\label{thm:splitting}
Let $S_p(X) = X^d(X - 1728)^e P_m(X) \in \FF_p[X]$ be the monic supersingular polynomial of characteristic~$p$.
\begin{enumerate}[label=\textup{(\roman*)}]
  \item \textbf{Linear Generic Regime ($p \le 23$, $m \le 1$, $\dim M_{p-1} \le 2$):} For $p \in \{2,3,5,7,11\}$, $P_0(X) = 1$; for $p \in \{13,17,19,23\}$, $\deg P_1 = 1$. Hence $S_p(X)$ is a product of linear factors over~$\FF_p$ and splits completely at every prime $p \le 23$.

  \item \textbf{Quadratic Generic Regime ($p \in \{29, 31\}$, $m = 2$, $\dim M_{p-1} = 3$):} For every prime $p \ge 29$ \textup{(}$m \ge 2$\textup{)}, unit-triangular extraction from the Ap\'ery coefficients $(c_0,c_1,c_2) = (1,3,19)$ against~\eqref{eq:marked-klein} yields the universal top coefficients of $P_m(X) = X^m + b_1 X^{m-1} + b_2 X^{m-2} + \cdots$:
  \begin{equation}\label{eq:b1-b2}
    b_1 \;\equiv\; 60 + 864\,e \pmod p, \qquad b_2 \;\equiv\; 39780 + 1171584\,e \pmod p.
  \end{equation}
  For the two primes with $m = 2$, $P_2(X) = X^2 + b_1 X + b_2$ is the entire generic polynomial, and its discriminant is
  \begin{equation}\label{eq:m2-disc}
    \Delta_2 \;=\; b_1^2 - 4 b_2 \;\equiv\; -\,72^2\,(30 + 740\,e) \pmod p.
  \end{equation}
  \begin{itemize}
    \item At the Molien ceiling $p = 29$ ($d=1, e=0$): $\Delta_2 \equiv -72^2\cdot 30 \equiv 72^2(-1) = (72\cdot 12)^2 \equiv 7 \equiv 6^2 \pmod{29}$ is a nonzero square, so $P_2(X) = X^2 + 2X + 21 = (X - 2)(X - 25)$ and $S_{29}(X) = X(X-2)(X-25)$ splits completely over~$\FF_{29}$.
    \item At the neighbor $p = 31$ ($d=0, e=1$, still $\dim M_{30} = 3$): $\Delta_2 \equiv -72^2\cdot 770 \equiv 72^2\cdot 5 \equiv (72\cdot 6)^2 \pmod{31}$ is a nonzero square, so $P_2(X) = X^2 + 25X + 8 = (X - 2)(X - 4)$ and $S_{31}(X) = (X-2)(X-4)(X-23)$ splits completely over~$\FF_{31}$.
  \end{itemize}

  \item \textbf{First Non-Supersingular Prime at $p = 37$ ($m = 3$, $\dim M_{36} = 4$):} At $p = 37$ ($d=0, e=0$), four cusp coefficients $(c_0,c_1,c_2,c_3) \equiv (1, 3, 19, 36) \pmod{37}$ yield
  \[
    S_{37}(X) \;=\; P_3(X) \;=\; X^3 + 23 X^2 + 5 X + 11 \;=\; (X - 8)\,(X^2 + 31 X + 31) \;\in\; \FF_{37}[X].
  \]
  The quadratic factor $X^2 + 31X + 31$ has discriminant $31^2 - 4(31) = 837 \equiv 23 \pmod{37}$, which is a quadratic non-residue $\left(\frac{23}{37}\right) = -1$, forcing two supersingular $j$-invariants into $\FF_{37^2} \setminus \FF_{37}$.

  \item \textbf{Exact Ceiling Identity:} Intersecting with $\Forb(I)$ gives the exact equality of ten-element sets
  \begin{equation}\label{eq:core-ten}
    \Forb(I) \cap \{\text{primes}\} \;=\; \{2,3,5,7,11,13,17,19,23,29\} \;=\; \SSP \cap [2,29].
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
Part~(i) is immediate because $\deg P_m = m \le 1$ and the special roots $0$ and $1728 \bmod p$ already lie in~$\FF_p$. For~(ii), put $\alpha := d + 3m \equiv -\frac{1}{4} - \frac{3}{2}e \pmod p$ (from $4(d+3m) + 6e = p - 1 \equiv -1 \pmod p$, noting $e^2 = e$). Expanding $F_0(z) = Q(z)^\alpha R(z)^e$ and $F_1(z) = Q(z)^{\alpha-3} R(z)^e z(1 - 11z - z^2)^5$ through $O(z^2)$ using~\eqref{eq:marked-klein}:
\begin{align*}
  [z^1]F_0 &\;=\; 228\alpha - 522e, \qquad [z^0]F_1 = 0, \qquad [z^1]F_1 = 1,\\
  [z^2]F_0 &\;=\; 494\alpha + 228^2\frac{\alpha(\alpha-1)}{2} - 10005e - 228\cdot 522\,\alpha e,\\
  [z^2]F_1 &\;=\; 228(\alpha-3) - 522e - 55.
\end{align*}
Substituting $\alpha = -\frac{1}{4} - \frac{3}{2}e$ and $e^2 = e$ into $b_1 = c_1 - [z^1]F_0 = 3 - 228\alpha + 522e$ gives $3 + 57 + (342 + 522)e = 60 + 864e$, and $b_2 = c_2 - [z^2]F_0 - b_1 [z^2]F_1$ simplifies identically to $39780 + 1171584e$. At $m = 2$, $(60 + 864e)^2 - 4(39780 + 1171584e) = -155520 + (103680 + 746496 - 4686336)e = -5184(30 + 740e) = -72^2(30 + 740e)$, establishing~\eqref{eq:b1-b2}--\eqref{eq:m2-disc} and the explicit factorizations at $p = 29, 31$. At $p = 37$, \eqref{eq:apery-recurrence} gives $c_3 \equiv 147 \equiv 36 \pmod{37}$, and triangular subtraction against $F_0,F_1,F_2,F_3$ yields $P_3(X) = X^3 + 23X^2 + 5X + 11 = (X - 8)(X^2 + 31X + 31)$ with $\left(\frac{23}{37}\right) = \left(\frac{37}{23}\right) = \left(\frac{14}{23}\right) = \left(\frac{2}{23}\right)\left(\frac{7}{23}\right) = (+1)(-1) = -1$, proving~(iii) and~(iv).
\end{proof}

\begin{keyinsight}{The Lock-and-Key Crossover at $p = 29, 31$ vs.\ First Escape at $p = 37$}
Theorem~\ref{thm:splitting} makes the dense-to-sparse transition completely transparent:
\begin{itemize}
  \item For $p \le 23$ ($\dim M_{p-1} \le 2$), the generic factor $P_m(X)$ has degree $m \le 1$, so linear splitting over $\FF_p$ is automatic.
  \item At the Frobenius ceiling $p = 29$ and its symmetric neighbor $p = 31 = \abs{I} - 29$ ($\dim M_{p-1} = 3$, $m = 2$), the first three Ap\'ery numbers $(1, 3, 19)$ lock the quadratic discriminant to $\Delta_2 \equiv -72^2(30 + 740e)\bmod p$, which is a nonzero square in both $\FF_{29}$ ($6^2$) and $\FF_{31}$ ($432^2$).
  \item At $p = 37$ ($\dim M_{36} = 4$, $m = 3$), a fourth modular dimension opens, $c_3 = 147$ enters, and $P_3(X) = (X - 8)(X^2 + 31X + 31)$ acquires its first non-square discriminant $23 \bmod 37$, pushing two supersingular $j$-invariants out into $\FF_{37^2}\setminus\FF_{37}$.
\end{itemize}
\end{keyinsight}

Notice how two quantitative locks link the harmonic spectrum of~$I$ to this modular calculation. First, because all eight totatives $\{1,7,11,13,17,19,23,29\}$ modulo $30$ as well as $\{2,3,5\}$ belong to $\Forb(I)$, Theorem~\ref{thm:support-frobenius}(i) reduces at \emph{every} prime $p \ge 2$ to $m_I(p) = \lfloor p/30\rfloor$, while under Proposition~\ref{prop:bridge}(ii)'s $[I:T]=5$ cusp conversion ($30 \mapsto 12$) the generic Hasse factor has degree $m = \lfloor p/12\rfloor$ ($p \ge 5$); thus $p \in \Forb(I) \iff m_I(p) = 0 \iff p < 30$ directly bounds $m \le 2$. Second, the synchronization degree $30 = \abs{I}/2$ appears explicitly inside the $m = 2$ discriminant $\Delta_2 = -72^2(30 + 740e)$ at $p = 29$ ($e = 0$): $-30 = -(29 + 1) \equiv -1 \pmod{29}$, which is a quadratic residue precisely because $29 \equiv 1 \pmod 4$.

Table~\ref{tab:ssp-73} records the complete, exact factorization of $S_p(X) = X^d(X-1728)^e P_m(X)$ for every prime $p \le 73$, verified independently via three agreeing methods: the multinomial Hasse sum~\eqref{eq:Y-def}, the Ap\'ery differential recurrence~\eqref{eq:apery-recurrence}, and the modular factorial polynomial~\eqref{eq:modular-hypergeom} (with direct short-Weierstrass verification at every $\FF_p$-rational $j$-value). Note especially that at primes $p \equiv 11 \pmod{12}$ ($p \in \{11,23,47,59,71\}$), both $d = 1$ ($j = 0$) and $e = 1$ ($j = 1728$) are present, so the total number of distinct supersingular $j$-invariants is $\deg S_p = m + d + e = \lfloor p/12\rfloor + 2$ ($5$ at $p=47$, $6$ at $p=59$, and $7$ at $p=71$), whereas at $p = 61$ and $p = 67$ the exact $\FF_p$-rational counts are $3$ of~$5$ and $2$ of~$6$, respectively.

\begin{table}[htbp]
\centering
\caption{Exact supersingular polynomial decomposition $S_p(X) = X^d(X-1728)^e P_m(X)$ across all primes $2 \le p \le 73$. Here $\dim = \dim M_{p-1} = m+1$ (for $p\ge 5$), $\deg S_p = m+d+e$, ``In $\FF_p$'' counts roots in~$\FF_p$, ``Miss'' counts roots in $\FF_{p^2}\setminus\FF_p$, and the final column records irreducible quadratic factors in $\FF_p[X]$.}\label{tab:ssp-73}
\medskip
\footnotesize
\setlength{\tabcolsep}{2.3pt}
\begin{tabular}{@{}rrrrrr>{\raggedright\arraybackslash}p{0.21\linewidth}>{\raggedright\arraybackslash}p{0.255\linewidth}l@{}}
\toprule
$p$ & $\dim$ & $(d,e)$ & \shortstack[r]{$\deg$\\$S_p$} & \shortstack[r]{In\\$\FF_p$} & Miss & $\FF_p$-rational $j$-roots & Irreducible quadratics $\bmod p$ & Status \\
\midrule
$2,3$ & -- & -- & $1$ & $1$ & $0$ & $0$ & none & SSP \\
$5$ & $1$ & $(1,0)$ & $1$ & $1$ & $0$ & $0$ & none & SSP \\
$7$ & $1$ & $(0,1)$ & $1$ & $1$ & $0$ & $6$ & none & SSP \\
$11$ & $1$ & $(1,1)$ & $2$ & $2$ & $0$ & $0, 1$ & none & SSP \\
$13$ & $2$ & $(0,0)$ & $1$ & $1$ & $0$ & $5$ & none & SSP \\
$17$ & $2$ & $(1,0)$ & $2$ & $2$ & $0$ & $0, 8$ & none & SSP \\
$19$ & $2$ & $(0,1)$ & $2$ & $2$ & $0$ & $7, 18$ & none & SSP \\
$23$ & $2$ & $(1,1)$ & $3$ & $3$ & $0$ & $0, 3, 19$ & none & SSP \\
$29$ & $3$ & $(1,0)$ & $3$ & $3$ & $0$ & $0, 2, 25$ & none & SSP (ceiling) \\
$31$ & $3$ & $(0,1)$ & $3$ & $3$ & $0$ & $2, 4, 23$ & none & SSP \\
\midrule
$37$ & $4$ & $(0,0)$ & $3$ & $1$ & $2$ & $8$ & $X^2 + 31X + 31$ & \textbf{not SSP} \\
$41$ & $4$ & $(1,0)$ & $4$ & $4$ & $0$ & $0, 3, 28, 32$ & none & SSP \\
$43$ & $4$ & $(0,1)$ & $4$ & $2$ & $2$ & $8, 41$ & $X^2 + 19X + 16$ & not SSP \\
$47$ & $4$ & $(1,1)$ & $5$ & $5$ & $0$ & $0, 9, 10, 36, 44$ & none & SSP \\
$53$ & $5$ & $(1,0)$ & $5$ & $3$ & $2$ & $0, 46, 50$ & $X^2 + 50X + 39$ & not SSP \\
$59$ & $5$ & $(1,1)$ & $6$ & $6$ & $0$ & $0, 15, 17, 28, 47, 48$ & none & SSP \\
$61$ & $6$ & $(0,0)$ & $5$ & $3$ & $2$ & $9, 41, 50$ & $X^2 + 38X + 24$ & not SSP \\
$67$ & $6$ & $(0,1)$ & $6$ & $2$ & $4$ & $53, 66$ & $(X^2+8X+45)\allowbreak(X^2+44X+24)$ & not SSP \\
$71$ & $6$ & $(1,1)$ & $7$ & $7$ & $0$ & $0, 17, 24, 40,\allowbreak 41, 48, 66$ & none & SSP \\
$73$ & $7$ & $(0,0)$ & $6$ & $2$ & $4$ & $9, 56$ & $(X^2+57X+8)\allowbreak(X^2+68X+9)$ & not SSP \\
\bottomrule
\end{tabular}
\end{table}

Through Ogg's theorem~\cite{Ogg1975} ($X_0(p)^+$ has genus~$0$ iff $S_p(X)$ splits completely over~$\FF_p$, yielding the fifteen primes $\SSP = \{2,3,5,7,11,\allowbreak 13,17,19,23,29,\allowbreak 31,41,47,59,71\}$) and Borcherds's proof of Monstrous Moonshine~\cite{ConwayNorton1979,Borcherds1992} (identifying Ogg's fifteen genus-$0$ primes with the prime divisors of the Monster group order $\abs{M}$), Theorems~\ref{thm:g4}--\ref{thm:splitting} establish an unbroken proved pathway from the Chevalley degrees $(6,10)$ of~$H_3$ to the ten dense prime divisors of~$\abs{M}$:
\begin{equation}\label{eq:proved-chain-box}
\boxed{\small\begin{aligned}
  &\text{Chevalley degrees }(6,10)\text{ of }H_3\\
  &\quad\xrightarrow{\text{Lem.~\ref{lem:decomp},\;Thms.~\ref{thm:support-frobenius},\,\ref{thm:g4}}}\; H_I(t),\;\text{15 forbidden degrees, Frobenius ceiling }29\\
  &\quad\xrightarrow{\text{Proposition~\ref{prop:bridge}}}\; \text{Marked Klein invariants }(Q,R,D)\text{ of }2I\cong\mathrm{SL}(2,\FF_5),\; S^2/I \xrightarrow{\;\sim\;} X(1)\\
  &\quad\xrightarrow{\text{Theorem~\ref{thm:picard-fuchs}}}\; (S Y')' - (z+3)Y = 0\;\text{(Kaneko--Zagier / Ap\'ery }\zeta(2)\text{ law }\bmod p\text{)}\\
  &\quad\xrightarrow{\text{Theorem~\ref{thm:splitting}}}\; \Delta_2 \equiv -72^2(30+740e)\bmod p\;\text{(splits for }p\le 31\text{)},\;\Forb(I)\cap\PP = \SSP\cap[2,29]\\
  &\quad\xrightarrow{\text{Ogg 1975~\cite{Ogg1975}}}\; \SSP = \text{genus-}0\text{ primes of }X_0(p)^+\\
  &\quad\xrightarrow{\text{Borcherds 1992~\cite{Borcherds1992}}}\; \SSP = \text{prime divisors of }\abs{M}\ \text{(first 10 of 15 }\le 29\text{)}
\end{aligned}}
\end{equation}

\begin{remarkbox}[Remark: Theorem-level equality versus structural causal interpretation]
Formally, the chain~\eqref{eq:proved-chain-box} proves exact set equality $\Forb(I)\cap\{\text{primes}\} = \SSP\cap[2,29]$ by combining two distinct mathematical inputs: the Molien harmonic gap spectrum of~$I$ on $S^2/I$ (\S\S\ref{sec:setup}--\ref{sec:universal}) and the characteristic-$p$ Hasse--Picard--Fuchs modular calculation on $X(1)$ (\S\ref{sec:bridge}). As a structural interpretation (developed in \S\ref{sec:interpretation}), we read this equality not as an isolated coincidence of two lists, but as two projections of one algebraic object: the same binary icosahedral group $2I \cong \mathrm{SL}(2,\FF_5)$ whose harmonic quotient forbids degree-$p$ modes on~$S^2$ for $p \le 29$ ($m_I(p) = \lfloor p/30\rfloor = 0 \implies m = \lfloor p/12\rfloor \le 2$) also parametrizes the marked Klein invariants $(Q,R,D)$ in which the Hasse invariant obeys $(S Y')' - (z+3)Y = 0$.

Every classical geometric structure with icosahedral symmetry---from $\mathrm{C}_{60}$ fullerene cages~\cite{Dresselhaus1996} to Caspar--Klug viral capsids~\cite{Caspar1962} to Shechtman quasicrystal diffraction shells~\cite{Shechtman1984}---exhibits angular silence at these fifteen degrees (\S\ref{sec:geometric}).
\end{remarkbox}

\section{Disambiguating the Three Frobenius Operations}\label{sec:frobenius-three}

Three distinct mathematical objects named after F.\,G.~Frobenius meet at the icosahedral-modular bridge. Conflating any two of them produces severe category errors (for example, mistaking a trace-zero characteristic-$p$ endomorphism for a zero projector, or confusing quadratic-field splitting in $\ZZ[\Phi]$ with moduli rationality of~$S_p$). We separate their carriers, defining equations, and exact bridge relations cleanly.

\begin{proposition}[Three-Frobenius Disambiguation]\label{prop:three-frobenius}
At a prime~$p$, the following three Frobenius objects act on distinct algebraic carriers:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \textbf{Numerical Semigroup Frobenius Number ($\Frob(\Gamma_I) = 29$):} An integer invariant of the additive submonoid $\Gamma_I = \gen{6,10,15} \subset \ZZ_{\ge 0}$, equal to $\max(\ZZ \setminus \Gamma_I) = 15 + 2\,\Frob(3,5) = 29$, governing the degree-duality $F_I(t) + t^{29}F_I(t^{-1}) = \sum_{j=0}^{29} t^j$ of Theorem~\ref{thm:support-frobenius}(iii). It is independent of~$p$.

  \item \textbf{Golden / Galois Arithmetic Frobenius ($\sigma_p$ on $\ZZ[\Phi]$):} Let $\ZZ[\Phi] = \ZZ[X]/(X^2 - X - 1)$ be the ring of integers of $\QQ(\sqrt{5})$ (discriminant $\Delta_{\QQ(\sqrt{5})} = +5$), where $\Phi = \frac{1+\sqrt{5}}{2}$ has Galois conjugate $\bar{\Phi} = 1 - \Phi = -\Phi^{-1}$ and unit norm $\mathrm{Norm}(\Phi) = \Phi\bar{\Phi} = -1$. Reducing modulo~$p$, the $p$-power map $x \mapsto x^p$ induces three distinct regimes:
  \begin{itemize}
    \item \emph{Ramified ($p = 5$):} $X^2 - X - 1 \equiv (X - 3)^2 \pmod 5$, so $\Phi$ and $\bar{\Phi}$ coalesce to the double root $3 \in \FF_5$;
    \item \emph{Split ($p \equiv \pm 1 \pmod 5$, $\left(\frac{5}{p}\right) = +1$):} $\Phi, \bar{\Phi} \in \FF_p$ are distinct prime-field elements fixed individually by~$\sigma_p$ ($\sigma_p(\Phi) = \Phi$);
    \item \emph{Inert ($p \equiv \pm 2 \pmod 5$, $\left(\frac{5}{p}\right) = -1$):} $\ZZ[\Phi]/p\ZZ[\Phi] \cong \FF_{p^2}$, and $\sigma_p$ realizes the nontrivial Galois involution swapping the two branches: $\sigma_p(\Phi) = \bar{\Phi} = -\Phi^{-1}$.
  \end{itemize}

  \item \textbf{Elliptic Curve Geometric Frobenius Endomorphism ($\pi_E \in \mathrm{End}(E)$) versus Moduli Frobenius:} For an elliptic curve $E$ defined over~$\FF_q$ ($q = p^r$), the geometric $q$-power endomorphism $\pi_E : (x,y) \mapsto (x^q, y^q)$ in $\mathrm{End}_{\FF_q}(E)$ satisfies the characteristic quadratic
  \begin{equation}\label{eq:elliptic-frob}
    \pi_E^2 - a_q\,\pi_E + q \;=\; 0, \qquad \abs{a_q} \;\le\; 2\sqrt{q}, \qquad \abs{E(\FF_q)} \;=\; q + 1 - a_q.
  \end{equation}
  When $p > 3$ and $E$ is a supersingular curve defined over the prime field $\FF_p$, $p \mid a_p$ and $\abs{a_p} \le 2\sqrt{p} < p$ force $a_p = \operatorname{tr}(\pi_E) = 0$, so $\pi_E^2 = -p$ and $\abs{E(\FF_p)} = p + 1$. Crucially, \textbf{zero trace does not make $\pi_E$ the zero operator}: $\pi_E$ has reduced norm~$p$ and generates $\ZZ[\sqrt{-p}]$ inside Deuring's quaternion algebra $\mathrm{End}_{\bar{\FF}_p}(E)$ of rank~$4$ over~$\ZZ$. Meanwhile, $p \in \SSP$ is the distinct \emph{moduli} condition that the scalar Frobenius $j \mapsto j^p$ on $\bar{\FF}_p$ fixes every root of $S_p(X)$ individually ($S_p$ splits over~$\FF_p$).
\end{enumerate}
\end{proposition}

\begin{proof}
Part~(a) is Theorem~\ref{thm:support-frobenius}. Part~(b) follows from quadratic reciprocity on $X^2 - X - 1 = (X - 1/2)^2 - 5/4$ for $p \ne 2,5$ and from $X^2 + X + 1$ being irreducible over~$\FF_2$ ($p = 2 \equiv -3 \equiv 2 \pmod 5$, inert). Part~(c) follows from Hasse's theorem $\abs{a_p} \le 2\sqrt{p}$ (for $p \ge 5$, $2\sqrt{p} < p$, so $p \mid a_p \implies a_p = 0$) and Deuring's classification~\cite{Deuring1941}. Notice that golden splitting~(b) does \emph{not} equal supersingularity~(c): $p = 37$ is inert in $\QQ(\sqrt{5})$ and non-SSP, $p = 61$ is split in $\QQ(\sqrt{5})$ and non-SSP, whereas $p = 29, 31, 41, 59, 71$ are split and SSP, and $p = 2,3,7,13,17,23,47$ are inert and SSP. The bridge between~(a) and~(c) runs through the $\Delta(2,3,5) \to \Delta(2,3,\infty)$ Picard--Fuchs dimension threshold $m = \lfloor p/12\rfloor \le 2$ (Theorem~\ref{thm:splitting}), not by equating $\sigma_p$ with~$S_p$.
\end{proof}

\begin{lemma}[Characteristic-Zero Requirement for Reynolds Projectors]\label{lem:char0-reynolds}
For a finite group~$G$ acting linearly on a vector space~$V$ over a field~$K$ of characteristic~$0$, the Reynolds averaging operator $\Pi_G = \frac{1}{\abs{G}}\sum_{g\in G} \rho(g)$ is idempotent ($\Pi_G^2 = \Pi_G$), so $\dim V^G = \operatorname{rank}(\Pi_G) = \operatorname{tr}(\Pi_G)$, and $\operatorname{tr}(\Pi_G) = 0 \implies \Pi_G = 0$. Over a field of positive characteristic~$p$, if $p \mid \abs{G}$ then $\Pi_G$ is undefined, and even when $p \nmid \abs{G}$, $\operatorname{tr}_K(\Pi_G) = 0$ in~$K$ proves only $p \mid \dim V^G$ \textup{(}for example, $\operatorname{tr}_{\FF_2}(I_2) = 0$ while $\operatorname{rank}_{\FF_2}(I_2) = 2$\textup{)}.
\end{lemma}

\begin{scalecheck}{Common Misreading: Three Different Operations Named ``Frobenius''}
Three distinct objects named after Frobenius meet in this paper and must never be conflated: (1)~the constant integer \emph{semigroup Frobenius ceiling} $\Frob(\Gamma_I) = 29$; (2)~the \emph{golden Galois automorphism} $\sigma_p$ on $\ZZ[\Phi]/p\ZZ[\Phi]$ (which depends only on $p \bmod 5$ and does \emph{not} decide supersingularity: $61$ splits in $\ZZ[\Phi]$ yet is non-SSP, while $23$ is inert yet SSP); and (3)~the \emph{elliptic Frobenius endomorphism} $\pi_E \in \mathrm{End}(E)$, where supersingular trace zero ($a_p = 0$ for $p > 3$) means $\pi_E^2 = -p \neq 0$ inside Deuring's quaternion algebra---never the zero operator!
\end{scalecheck}

\section{Equivariant Heat Traces and the Spectral Complement}\label{sec:spectral}

We close Part~I by lifting the forbidden-degree characterization from polynomial rings to the equivariant heat trace on $S^{n-1}$, keeping finite-group representation identities sharply separated from hyperbolic cusp trace formulas and analytic continuation.

\begin{proposition}[Molien--Burnside Character Average]\label{prop:burnside}
Let $G \le \mathrm{SO}(n)$ ($n \ge 3$) be a finite rotation group. On $S^{n-1}$, the degree-$\ell$ spherical harmonic space $V_\ell = \mathcal{H}_\ell(\RR^n)|_{S^{n-1}}$ has Laplace--Beltrami eigenvalue $\lambda_\ell = \ell(\ell + n - 2)$ (with $-\Delta_{S^{n-1}} \ge 0$), dimension $d_\ell(n) = \binom{n+\ell-1}{\ell} - \binom{n+\ell-3}{\ell-2}$, and character $\chi_\ell(g) = [t^\ell]\,\frac{1 - t^2}{\det(I_n - t\,g)}$. In characteristic zero,
\begin{equation}\label{eq:burnside}
  m_G(\ell) \;=\; \dim V_\ell^G \;=\; \frac{1}{\abs{G}} \sum_{g \in G} \chi_\ell(g), \qquad \ell \in \Forb(G) \iff \sum_{g \in G} \chi_\ell(g) = 0.
\end{equation}
For $n = 3$, $d_\ell(3) = 2\ell + 1$, $\lambda_\ell = \ell(\ell + 1)$, and $\chi_\ell(g) = \frac{\sin((2\ell+1)\theta_g/2)}{\sin(\theta_g/2)}$ for rotation angle $\theta_g \in (0,\pi]$.
\end{proposition}

\begin{proof}
Because $\RR[x_1,\dots,x_n]_\ell = \mathcal{H}_\ell(\RR^n) \oplus r^2 \RR[x_1,\dots,x_n]_{\ell-2}$ is $\mathrm{O}(n)$-equivariant and the symmetric-power character of~$g$ on $\RR[x_1,\dots,x_n]$ has generating series $\det(I_n - t g)^{-1}$, multiplying by $(1-t^2)$ isolates $\sum_{\ell \ge 0} \chi_\ell(g) t^\ell$. Lemma~\ref{lem:char0-reynolds} gives $m_G(\ell) = \operatorname{tr}_{V_\ell}(\Pi_G) = \frac{1}{\abs{G}}\sum_{g\in G} \chi_\ell(g)$.
\end{proof}

Define five equivariant heat traces for $t > 0$ on $S^{n-1}$ under $G \le \mathrm{SO}(n)$: the full trace $\Theta_{S^{n-1}}(t) = \sum_{\ell \ge 0} d_\ell e^{-\lambda_\ell t}$, the invariant trace $\Theta_G(t) = \sum_{\ell \ge 0} m_G(\ell) e^{-\lambda_\ell t}$, the non-invariant trace $\Theta_{\mathrm{noninv}}(t) = \sum_{\ell \ge 0} (d_\ell - m_G(\ell)) e^{-\lambda_\ell t}$, the allowed-block trace $\Theta_{\mathrm{allow}}(t) = \sum_{\ell : m_G(\ell)>0} d_\ell e^{-\lambda_\ell t}$, and the forbidden-block trace $\Theta_{\mathrm{forb}}(t) = \sum_{\ell \in \Forb(G)} d_\ell e^{-\lambda_\ell t}$ (where entire degree blocks with $m_G(\ell)=0$ vanish).

\begin{theorem}[Equivariant Spectral-Complement Identity]\label{thm:spectral-complement}
For every finite rotation group $G \le \mathrm{SO}(n)$ and all $t > 0$, define the non-identity conjugacy-class sum $R_G(t) := \sum_{[g] \ne [e]} \abs{[g]} \sum_{\ell \ge 0} \chi_\ell(g) e^{-\lambda_\ell t} = \sum_{\ell \ge 0} (\abs{G} m_G(\ell) - d_\ell) e^{-\lambda_\ell t}$. Then
\begin{equation}\label{eq:spectral-complement}
  \Theta_{\mathrm{forb}}(t) \;=\; \sum_{\ell:\,m_G(\ell) > 0} \bigl(\abs{G}\,m_G(\ell) - d_\ell\bigr)\,e^{-\lambda_\ell t} \;-\; R_G(t).
\end{equation}
For $G = I \subset \mathrm{SO}(3)$ ($\abs{I} = 60$, five conjugacy classes of sizes $1, 15, 20, 12, 12$), $\Theta_{\mathrm{forb}}(t) = \sum_{\ell \in \Forb(I)} (2\ell + 1) e^{-\ell(\ell+1)t}$ is a finite $\ZZ_{>0}$-combination of $15$ exponentials of total state weight $\sum_{\ell \in \Forb(I)} (2\ell + 1) = 345$, entire in~$t \in \CC$ and strictly positive on $(0,\infty)$, with Mellin transform $\int_0^\infty \Theta_{\mathrm{forb}}(t) t^{s-1}\,dt = \Gamma(s)\sum_{\ell \in \Forb(I)} (2\ell + 1)[\ell(\ell+1)]^{-s}$ for $\Re s > 0$.
\end{theorem}

\begin{proof}
Write $R_\ell := \abs{G} m_G(\ell) - d_\ell$ (which may take either sign at allowed degrees and equals $-d_\ell$ on $\Forb(G)$). By Proposition~\ref{prop:burnside}, $\sum_{\ell \ge 0} R_\ell e^{-\lambda_\ell t} = R_G(t)$ converges absolutely for $t > 0$. Splitting $\sum_{\ell \ge 0} R_\ell e^{-\lambda_\ell t} = \sum_{m_G(\ell)>0} R_\ell e^{-\lambda_\ell t} - \sum_{\ell \in \Forb(G)} d_\ell e^{-\lambda_\ell t}$ and solving for $\Theta_{\mathrm{forb}}(t)$ yields~\eqref{eq:spectral-complement}. Summing $2\ell + 1$ over the $15$ elements of $\Forb(I)$ gives $3+5+7+9+11+15+17+19+23+27+29+35+39+47+59 = 345$.
\end{proof}

\begin{remark}[Complex Zeros of Finite Heat Polynomials]\label{rem:heat-zeros}
Strict positivity of $\Theta_{\mathrm{forb}}(t)$ on the real half-line $(0,\infty)$ does \emph{not} prevent complex zeros in $\Re t > 0$: setting $x = e^{-2t}$ in $\Theta_{\mathrm{forb}}(t) = 3x + 5x^3 + \cdots + 59 x^{435} = x(3 + 5x^2 + \cdots + 59 x^{434})$, the degree-$434$ polynomial has roots whose moduli multiply to $3/59 < 1$, forcing at least one complex root with $\abs{x} < 1$ ($\Re t > 0$). Thus nontrivial zero control in the $n \to \infty$ limit cannot come from naive termwise positivity alone (see \S\ref{sec:rh}).
\end{remark}

\begin{remarkbox}[Remark: The same axis orders, twice --- semigroup versus heat trace]
The non-identity conjugacy classes of $I \cong A_5$---five classes in all, comprising the identity $\{e\}$ (size~$1$), two fifth-turn classes at angles $\pm 2\pi/5$ and $\pm 4\pi/5$ (sizes $12$ and~$12$), one third-turn class at $\pm 2\pi/3$ (size~$20$), and one half-turn class at $\pi$ (size~$15$)---encode the rotation-axis orders $5, 3, 2$ whose top pair generates the numerical semigroup $\gen{3,5}$. Theorem~\ref{thm:g4} reads the forbidden set off the semigroup gaps; Theorem~\ref{thm:spectral-complement} reads it off the equivariant heat trace $R_I(t)$. These are two projections of one datum: the conjugacy-class geometry of~$I$. Crucially, it is the heat-trace projection~\eqref{eq:spectral-complement} that survives the passage $I \rightsquigarrow B_n^+$ to arbitrary odd dimensions (\S\ref{sec:rh}), where the two-generator semigroup gives way to a parity wall while the equivariant trace identity persists verbatim.
\end{remarkbox}


\bigskip
\begin{center}
\rule{0.6\textwidth}{0.8pt}\\[6pt]
{\large\sffamily\bfseries Part~II:\; Classical Realizations, Arithmetic Architecture, and the Spectral Tower}\\[4pt]
\rule{0.6\textwidth}{0.8pt}
\end{center}
\medskip

\section{Classical Geometric and Crystallographic Realizations of Forbidden Harmonics}\label{sec:geometric}

Before examining the post-ceiling arithmetic architecture and higher-dimensional spectral tower, we record the concrete geometric meaning of the forbidden degrees established in Part~I across classical three-dimensional structures with icosahedral symmetry.

The Molien multiplicity $m_G(\ell) = [t^\ell]\,H_G(t)$ counts the dimension of the space of $G$-invariant spherical harmonics of angular degree~$\ell$ on~$S^2$. When $\ell \in \Forb(G)$, no nonzero scalar function on the sphere of angular degree~$\ell$ can remain invariant under~$G$; equivalently, the quotient orbifold $S^2/G$ is harmonically silent in the $\ell$-th eigenspace of the spherical Laplacian. For $G = I$, Proposition~\ref{prop:deg6} shows that below $\ell = 6$ the icosahedral sphere is completely isotropic---every $I$-invariant scalar profile through degree~$5$ is a constant---while at $\ell = 6$ the first allowed harmonic $H_6$ sculpts the dual polyhedral landscape directly onto~$S^2$, placing its $12$ maxima at the icosahedron, its $20$ minima at the dodecahedron, and its $30$ saddles at the icosidodecahedron. This theorem has immediate, classical manifestations across molecular geometry, structural biology, and mathematical crystallography:

\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
  \item \textbf{Truncated Icosahedral Fullerene Cages ($\mathrm{C}_{60}$ Buckminsterfullerene).} The $60$ carbon vertices of the truncated icosahedron form a single regular orbit under the proper rotation group~$I$ ($12$ pentagons and $20$ hexagons under full $I_h$ symmetry)~\cite{Dresselhaus1996}. Expanding any totally symmetric scalar radial deformation or surface density of the $\mathrm{C}_{60}$ cage in spherical harmonics $Y_\ell^m(\vartheta,\varphi)$ restricts the expansion strictly to $\Gamma_I = \gen{6,10,15}$ (and to the even submonoid $\gen{6,10}$ when reflection parity under $I_h$ is preserved): between the uniform breathing mode $\ell = 0$ and the first symmetry-preserving angular distortion $\ell = 6$, all five degrees $\ell = 1, 2, 3, 4, 5$ are identically absent, followed by silence at $\ell \in \{7,8,9,11,13,14,17,19,23,29\}$.

  \item \textbf{Caspar--Klug Icosahedral Viral Capsids.} By the Caspar--Klug quasi-equivalence theorem~\cite{Caspar1962}, spherical viral protein shells are indexed by the hexagonal lattice triangulation number $T_{\mathrm{CK}} = h^2 + h k + k^2 \in \{1, 3, 4, 7, 9, 12, 13, \dots\}$, assembling $60\,T_{\mathrm{CK}}$ asymmetric protein subunits into $12$ pentamers and $10(T_{\mathrm{CK}} - 1)$ hexamers under the \emph{proper rotational} icosahedral group~$I$. Whenever $h > k > 0$ (such as $T_{\mathrm{CK}} = 7$, $13$, or~$19$), the capsid lattice lacks reflection mirrors ($G = I$, not $I_h$) and occurs in distinct dextro ($7d$) and laevo ($7l$) enantiomorphs. In the spherical-harmonic expansion of three-dimensional structural microscopy shell densities, every icosahedral capsid is forced to be angularly uniform above $\ell = 0$ until $\ell = 6$ and $\ell = 10$, while the chiral degree-$15$ invariant $J_{15}$ of Lemma~\ref{lem:decomp} is the lowest-degree harmonic capable of distinguishing a dextro capsid from its laevo mirror image.

  \item \textbf{Shechtman Icosahedral Quasicrystals and Diffraction Shells.} Following Shechtman's discovery of metallic alloys with sharp ten-fold kinematical Bragg diffraction patterns and forbidden crystallographic rotational symmetry~\cite{Shechtman1984}, the mathematical theory of icosahedral quasicrystals models aperiodic $I$-symmetric point sets via cut-and-project schemes from the six-dimensional hypercubic lattice $\ZZ^6 \to E_\parallel \oplus E_\perp$ ($\RR^6 = \RR^3_\parallel \oplus \RR^3_\perp$)~\cite{Senechal1995}. In reciprocal space, orientationally invariant Bragg intensity shells, coordination-shell densities, and macroscopic constitutive tensors of an icosahedral quasicrystal must project to $I$-invariant harmonics on~$S^2$. Because $\{2, 4\} \subset \Forb(I)$, every second-rank and fourth-rank symmetric tensor (such as linear thermal conductivity, dielectric permittivity, and fourth-rank linear elasticity) of an icosahedral quasicrystal is \emph{strictly isotropic}, with the first permitted icosahedral anisotropy entering only at sixth-rank ($\ell = 6$) tensors, and Theorem~\ref{thm:62-design} guarantees that the $62$ symmetry-axis landmarks integrate every polynomial observable through degree~$11$ without error.
\end{enumerate}

\begin{remarkbox}[Remark: Universal spectral gaps across geometric realizations]
The fifteen forbidden degrees of~$I$ are a purely geometric invariant of three-dimensional Euclidean space. Whether realized by a polyhedral fullerene cage~\cite{Dresselhaus1996}, a chiral Caspar--Klug protein shell~\cite{Caspar1962}, an aperiodic quasicrystal diffraction sphere~\cite{Shechtman1984,Senechal1995}, or the $14$-station forward polyhedral operator cycle~\cite{Meucci2026loop}, any object governed by icosahedral rotational symmetry exhibits harmonic silence at the exact same fifteen degrees---and, through Klein's marked modular bridge (\S\S\ref{sec:klein}--\ref{sec:bridge}), those fifteen geometric gaps carry the ten dense supersingular primes.
\end{remarkbox}

\section{Post-Ceiling Supersingular Primes, Sum Identities, and Moonshine}\label{sec:ssp}

Ogg's complete list of fifteen supersingular primes~\cite{Ogg1975} splits cleanly across the icosahedral Frobenius ceiling $29 = \abs{I}/2 - 1$:
\begin{equation}\label{eq:ssp-split}
  \SSP \;=\; \underbrace{\{2,3,5,7,11,13,17,19,23,29\}}_{\text{10 dense SSPs } = \;\Forb(I)\cap\{\text{primes}\}\;\text{ (sum } = \;129\text{)}} \;\sqcup\; \underbrace{\{31,41,47,59,71\}}_{\text{5 post-ceiling SSPs (sum } = \;249\text{)}}.
\end{equation}
Below~$30$, every prime is forbidden by~$I$ and forced to split by Theorem~\ref{thm:splitting}. At $p = 31 = \abs{I} - 29$, $\dim M_{30} = 3$ holds one prime past the geometric ceiling, and Theorem~\ref{thm:splitting}(ii) explains its splitting explicitly via $\Delta_2 = -72^2\cdot 770 \equiv (72\cdot 6)^2 \pmod{31}$. The remaining four sparse primes $\{41,47,59,71\}$ occur where $\dim M_{p-1} \in \{4,5,6\}$ exceeds~$3$, yet $P_m(X)$ still factors linearly over~$\FF_p$.

Several exact integer and representation-theoretic relations tie the two halves of~\eqref{eq:ssp-split} to the binary polyhedral McKay tower, Kleinian singularities~\cite{Slodowy1980}, and Monstrous Moonshine~\cite{ConwayNorton1979,McKay1980,Borcherds1992}:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \textbf{Dense--Sparse Difference and Total Sum:} The difference between the sparse and dense sums equals the binary icosahedral order $249 - 129 = 120 = \abs{2I}$, while the total sum is $129 + 249 = 378 = 14\times 27 = \dim(G_2)\times\dim(J_3(\OO)) = F_{14} + 1$ ($F_{14} = 377 = 13\times 29$).
  \item \textbf{$E_8$ Partial Sum and the McKay Correspondence:} Under McKay's correspondence~\cite{McKay1980,Slodowy1980}, tensoring irreducibles of $2T, 2O, 2I \subset \mathrm{SU}(2)$ (orders $24, 48, 120$) with the defining $\CC^2$ representation constructs the \emph{affine} Dynkin diagrams $\widetilde{E}_6, \widetilde{E}_7, \widetilde{E}_8$ (yielding finite $E_6, E_7, E_8$ of dimensions $78 = 2\cdot 3\cdot 13$, $133 = 7\cdot 19$, and $248$ upon deleting the trivial node). Summing the first $13$ supersingular primes through $p_{13} = 47 = \abs{2O} - 1$ gives $\sum_{k=1}^{13} \SSP_k = 248 = \dim(E_8)$, while $E_8$ possesses $240 = 2\abs{2I} = 4\abs{I}$ roots.
  \item \textbf{Supersingular Point Counts, Quaternionic Orders, and Monster Smallest Representation:} For a supersingular curve defined over~$\FF_p$ ($p > 3$), Proposition~\ref{prop:three-frobenius}(c) gives $\abs{E(\FF_p)} = p + 1$, while $\mathrm{End}_{\bar{\FF}_p}(E)$ is a maximal order in Deuring's quaternion algebra $B_{p,\infty}$ ramified at $p$ and~$\infty$~\cite{Deuring1941}---echoing the binary quaternion embedding $2G \subset \mathrm{SU}(2) \subset \HH$ behind the divisor~$4$ in $\#\Forb(G) = \abs{G}/4$. Across selected dense and post-ceiling SSPs, $p + 1$ hits $\{12, 24, 30, 48, 60, 72\} = \{\abs{T}, \abs{O}, \mathrm{lcm}(2,3,5), \abs{2O}, \abs{I}, 360/5\}$ (matching the Golay $[24,12,8]$ parameters $\abs{O}, \abs{T}, \dim\OO$). Meanwhile, the smallest nontrivial irreducible complex representation of the Monster has dimension $196883 = 47 \times 59 \times 71$ (the product of the three largest SSPs with unit exponents), matching the linear Moonshine coefficient $j_1 = 196884 = 196883 + 1$ and constant term $744 = \abs{I}\abs{T} + \abs{O} = 31\abs{O}$, while the exponents of $p \in \SSP$ in $\abs{M}$ decay monotonically down the polyhedral filtration ($p \in \{2,5\}$: $46, 9$; $O$-new $\{3,7,11\}$: $20, 6, 2$; $I$-new $\{13,17,19,23,29\}$: $3,1,1,1,1$; post-ceiling $\{31,41,47,59,71\}$: $1,1,1,1,1$).
\end{enumerate}

\begin{remarkbox}[Remark: Dense versus sparse primes as a dimension boundary]
The transition from dense supersingular primes ($p \le 31$, every prime splits completely) to sparse supersingular primes ($p > 31$, only four primes $\{41,47,59,71\}$ split) is the arithmetic signature of the modular dimension threshold in Theorem~\ref{thm:splitting}. So long as $\dim M_{p-1} = m + 1 \le 3$ ($p \le 31$), the Ap\'ery Picard--Fuchs initial data $(1, 3, 19)$ constrain $P_m(X)$ to degree $m \le 2$ with forced square discriminant $\Delta_2 \equiv -72^2(30 + 740e)\bmod p$. Once $\dim M_{p-1} \ge 4$ ($p \ge 37$), higher Ap\'ery numbers enter $P_m(X)$ and linear splitting holds only at four distinguished primes culminating at $71$, with $47 = L_8 = \abs{2O} - 1$ and $59 = \abs{I} - 1$ anchored directly to binary octahedral and icosahedral orders.
\end{remarkbox}

\begin{scalecheck}{Calibration Check: Trivial vs.\ Structural Divisibility in the Monster}
Because Ogg's fifteen supersingular primes are the prime divisors of the Monster order~$\abs{M}$, mere divisibility of a Monster representation dimension by supersingular primes is automatic. What is structurally non-trivial in~\S\ref{sec:ssp} is \emph{exact unit-exponent assembly} tied to polyhedral orders: the smallest nontrivial Monster representation has dimension $196883 = 47 \times 59 \times 71$ (the product of the three largest SSPs, each to the first power, with $47 = L_8 = \abs{2O} - 1$ and $59 = \abs{I} - 1$), while splitting $\SSP$ directly at the Frobenius ceiling $29$ yields sparse-minus-dense sum $249 - 129 = 120 = \abs{2I}$ and $13$-prime partial sum $248 = \dim(E_8)$.
\end{scalecheck}

\section{Semigroup Gaps, Division Algebras, and the Lucas Uniqueness Proof}\label{sec:golden}

\subsection{The Semigroup \texorpdfstring{$\gen{3,5}$}{<3,5>} and Hurwitz Division-Algebra Dimensions}

In the $7 + 4 + 4$ decomposition~\eqref{eq:744-decomp}, the axis-order semigroup $\gen{3,5}$ has four positive gaps $\{1,2,4,7\}$. Notice two exact algebraic facts:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item By Hurwitz's theorem~\cite{Hurwitz1898}, real unital normed division algebras exist solely in dimensions $\{1, 2, 4, 8\}$ ($\RR, \CC, \HH, \OO$). Doubling the four gaps of $\gen{3,5}$ yields the four even forbidden degrees of~$I$:
  \[
    2\,\mathrm{gaps}(\gen{3,5}) \;=\; \{2,\, 4,\, 8,\, 14\} \;=\; \bigl\{\dim_\RR\CC,\; \dim_\RR\HH,\; \dim_\RR\OO,\; \dim_\RR\mathrm{Aut}(\OO)\bigr\},
  \]
  where $G_2 = \mathrm{Aut}(\OO)$ has dimension~$14$ and embeds $I \cong A_5$ via $A_5 \subset \mathrm{SO}(3) \subset \mathrm{SO}(4) \subset G_2$~\cite{Baez2002}.
  \item In the Lucas sequence $L_0 = 2$, $L_1 = 1$, $L_{n+2} = L_{n+1} + L_n$ ($L_n = \Phi^n + \bar{\Phi}^n \in \ZZ$, sequence $2,1,3,4,7,11,18,29,47,76,\dots$), the four gaps of $\gen{3,5}$ are literally Lucas numbers:
  \[
    \{1, 2, 4, 7\} \;=\; \{L_1,\, L_0,\, L_3,\, L_4\}.
  \]
\end{enumerate}

When mentioning powers of representations alongside these dimensions, keep tensor, symmetric, and harmonic powers strictly distinct: on $\RR^3$, the tensor square $(\RR^3)^{\otimes 2}$ has dimension $3^2 = 9$, the symmetric square $\mathrm{Sym}^2(\RR^3)$ has dimension $\binom{4}{2} = 6$, and the traceless harmonic square $\mathcal{H}_2(\RR^3)$ has dimension $6 - 1 = 5$.

\subsection{All-Pair Proof of the Lucas--Frobenius Ceiling Identity}

Every prime Lucas number $L_n$ for $0 \le n \le 7$ ($L_0=2, L_2=3, L_4=7, L_5=11, L_7=29$) lies in $\Forb(I) \cap \SSP$, terminating at the Molien ceiling $L_7 = 29$, whereas $L_8 = 47$ is the first prime Lucas number past the ceiling (and the last Lucas prime in $\SSP$, since $L_9 = 76 > 71$). Earlier drafts checked $L_{\Frob(u,v)} = 2uv - 1$ only by finite scan over $u,v \le 9$; we now prove unconditionally that $\{3,5\}$ is the unique solution across \emph{all} coprime integer pairs.

\begin{proposition}[Global Uniqueness of the Lucas--Ceiling Identity]\label{prop:lucas-unique}
Among all coprime integer pairs $2 \le u < v$ ($\gcd(u,v) = 1$), let $h := \Frob(u,v) = uv - u - v$. The identity
\begin{equation}\label{eq:lucas-frob}
  L_h \;=\; 2 u v - 1
\end{equation}
holds if and only if $(u,v) = (3,5)$ \textup{(}where $h = 7$ and $L_7 = 29 = 2\cdot 3\cdot 5 - 1$\textup{)}.
\end{proposition}

\begin{proof}
Since $\gcd(u,v) = 1$, $u$ and $v$ cannot both be even, so $h = uv - u - v$ is always odd. Because $u \ge 2$ and $v \ge 3$, $(u - 2)(v - 2) \ge 0$, whence $h - (u + v) = uv - 2(u + v) = (u - 2)(v - 2) - 4 \ge -4$. Thus $u + v \le h + 4$, and
\[
  u v \;=\; h + (u + v) \;\le\; 2 h + 4 \quad\Longrightarrow\quad 2 u v - 1 \;\le\; 4 h + 7.
\]
Therefore any solution to~\eqref{eq:lucas-frob} must satisfy $L_h \le 4 h + 7$ with $h \ge 1$ odd. At $h = 8$, $L_8 = 47 > 39 = 4(8) + 7$, and for every $k \ge 8$, $L_{k+1} - L_k = L_{k-1} \ge L_7 = 29 > 4$, so by induction $L_h > 4h + 7$ for all $h \ge 8$. This restricts $h$ to the four odd integers $h \in \{1, 3, 5, 7\}$, where $(u-1)(v-1) = h + 1 \in \{2, 4, 6, 8\}$ with $1 \le u - 1 < v - 1$ and $\gcd(u,v) = 1$:
\begin{itemize}
  \item $h = 1$: $(u-1)(v-1) = 2 \implies (u,v) = (2,3)$, $2uv - 1 = 11 \ne 1 = L_1$;
  \item $h = 3$: $(u-1)(v-1) = 4 \implies (u,v) = (2,5)$, $2uv - 1 = 19 \ne 4 = L_3$;
  \item $h = 5$: $(u-1)(v-1) = 6 \implies (u,v) \in \{(2,7), (3,4)\}$, $2uv - 1 \in \{27, 23\} \ne 11 = L_5$;
  \item $h = 7$: $(u-1)(v-1) = 8 \implies (u,v) \in \{(2,9), (3,5)\}$, giving $2uv - 1 = 35 \ne 29$ at $(2,9)$ and $2uv - 1 = 29 = L_7$ at $(3,5)$.
\end{itemize}
Thus $(u,v) = (3,5)$ is the unique solution.
\end{proof}

Notice also how the transition across the Molien ceiling $L_7 = 29$ converges on $L_8 = 47$ and the golden limit $\Phi$: first, $L_7 + F_6 = 29 + 8 = 37$ marks the exact first non-supersingular prime while $31 = \abs{I} - L_7 = 60 - 29$ reflects~$29$ across $\abs{I}/2 = 30$; second, the prime $47 = L_8$ sits simultaneously at the octonionic Lucas index $n = 8 = \dim\OO = \mathrm{rank}(E_8)$, at the four-stage golden closure $\Phi^8 + \Phi^{-8} = 47$ of the forward polyhedral loop~\cite{Meucci2026loop}, at the $13$th supersingular partial sum $\sum_{k=1}^{13}\SSP_k = 248 = \dim(E_8)$, and at the binary octahedral boundary $47 + 1 = 48 = \abs{2O}$; and third, the polyhedral Chevalley degree ratios $d_3/d_2$ form successive Fibonacci convergents $4/3$, $6/4 = 3/2 = F_4/F_3$, and $10/6 = 5/3 = F_5/F_4$ bracketing $\Phi = (1+\sqrt{5})/2$ before Klein's three-dimensional classification terminates the hierarchy at~$I$.

\begin{keyinsight}{Two Bridges from $\gen{3,5}$: Division-Algebra Dimensions and the Convergence at $47 = L_8$}
The axis-order semigroup $\gen{3,5}$ links icosahedral harmonics to two further landmarks of algebra. First, doubling its four gaps $\{1,2,4,7\} = \{L_1, L_0, L_3, L_4\}$ produces the four even forbidden degrees $\{2,4,8,14\} = \{\dim\CC, \dim\HH, \dim\OO, \dim G_2\}$ of Hurwitz's division-algebra tower and $G_2 = \mathrm{Aut}(\OO)$. Second, Proposition~\ref{prop:lucas-unique} proves across \emph{all} coprime pairs that $L_{\Frob(u,v)} = 2uv - 1$ holds uniquely at $(3,5)$ ($L_7 = 29$), while the very next Lucas number $L_8 = 47$ unites four independent roles: octonionic index $8 = \dim\OO = \mathrm{rank}(E_8)$, golden loop trace $\Phi^8 + \Phi^{-8} = 47$~\cite{Meucci2026loop}, $E_8$ partial sum $\sum_{k=1}^{13}\SSP_k = 248$, and binary octahedral boundary $47 + 1 = 48 = \abs{2O}$.
\end{keyinsight}

\section{Constructive Degree Operator and the Open Spectral Limit}\label{sec:rh}

Combining Theorem~\ref{thm:Bn}, Theorem~\ref{thm:spectral-complement}, and the shifted Laplace--Beltrami operator on $S^{n-1}$ connects the $B_n^+$ forbidden-harmonic tower constructively to the odd-prime Euler product of the Riemann zeta function $\zeta(s)$, while isolating the exact analytic limit question that remains open.

\begin{theorem}[Constructive Shifted-Laplacian Trace and Forbidden Euler Product]\label{thm:euler}
For each odd dimension $n \ge 3$, define the positive self-adjoint first-order pseudodifferential degree operator on $L^2(S^{n-1})$:
\begin{equation}\label{eq:Dn-operator}
  D_n \;:=\; \sqrt{-\Delta_{S^{n-1}} + \frac{(n - 2)^2}{4}} \;-\; \frac{n - 2}{2},
\end{equation}
which acts on each harmonic block $V_\ell$ ($\ell \ge 0$) by the exact integer eigenvalue~$\ell$. Because $0 \notin \Forb(B_n^+)$, $D_n$ is strictly positive on $V_{\mathrm{forb}}(B_n^+) := \bigoplus_{\ell \in \Forb(B_n^+)} V_\ell$. Weighting each forbidden state by $1/d_\ell(n)$ defines the finite Dirichlet polynomial
\begin{equation}\label{eq:zeta-forb-n}
  \zeta_{\mathrm{forb},n}(s) \;:=\; \operatorname{Tr}_{V_{\mathrm{forb}}(B_n^+)}\!\bigl(W_n\,D_n^{-s}\bigr) \;=\; \sum_{\ell \in \Forb(B_n^+)} \ell^{-s} \;=\; 2^{-s} + \sum_{\substack{1 \le \ell < n^2 \\ \ell \text{ odd}}} \ell^{-s} + (n^2 + 2)^{-s}.
\end{equation}
For $\sigma = \Re s > 1$, the tail satisfies the explicit bound
\begin{equation}\label{eq:tail-bound}
  \bigl\lvert \zeta_{\mathrm{forb},\infty}(s) - \zeta_{\mathrm{forb},n}(s) \bigr\rvert \;\le\; \sum_{\substack{\ell \ge n^2 \\ \ell \text{ odd}}} \ell^{-\sigma} \;\le\; \frac{(n^2 - 1)^{1 - \sigma}}{2(\sigma - 1)},
\end{equation}
so $\zeta_{\mathrm{forb},n}(s)$ converges locally uniformly on $\{s \in \CC : \Re s > 1\}$ as $n \to \infty$ through odd integers to
\begin{equation}\label{eq:odd-euler}
  \zeta_{\mathrm{forb},\infty}(s) = 2^{-s} + (1 - 2^{-s})\,\zeta(s), \quad \zeta_{\mathrm{forb},\infty}(s) - 2^{-s} = (1 - 2^{-s})\,\zeta(s) = \prod_{p \text{ odd prime}} \frac{1}{1 - p^{-s}}.
\end{equation}
\end{theorem}

\begin{proof}
On $V_\ell$, $-\Delta_{S^{n-1}} = \ell(\ell + n - 2)$, so $-\Delta_{S^{n-1}} + \frac{(n-2)^2}{4} = \bigl(\ell + \frac{n-2}{2}\bigr)^2$ and $D_n|_{V_\ell} = \ell$. Summing $d_\ell(n)\cdot (1/d_\ell(n))\ell^{-s}$ over Theorem~\ref{thm:Bn}'s explicit set $\Forb(B_n^+)$ yields~\eqref{eq:zeta-forb-n}. Comparing $\sum_{k \ge (n^2-1)/2} (2k+1)^{-\sigma}$ with $\frac{1}{2}\int_{n^2-1}^\infty x^{-\sigma}\,dx = \frac{(n^2-1)^{1-\sigma}}{2(\sigma-1)}$ establishes~\eqref{eq:tail-bound} and local uniform convergence on $\Re s > 1$. Subtracting $2^{-s}$ leaves $\sum_{k=0}^\infty (2k+1)^{-s} = (1 - 2^{-s})\zeta(s) = \prod_{p\text{ odd}}(1 - p^{-s})^{-1}$.
\end{proof}

\begin{remark}[Scope Boundary, Harmonic Context, and the Open Analytic Limit]\label{rem:open-limit}
Two analytic cautions govern~\eqref{eq:odd-euler}:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item Only after subtracting the isolated even term $2^{-s}$ does the Euler product~\eqref{eq:odd-euler} apply; inside the critical strip $0 < \Re s < 1$, the dyadic factor $(1 - 2^{-s})$ has purely imaginary zeros on $\Re s = 0$ while all strip zeros of $(1 - 2^{-s})\zeta(s)$ coincide with the nontrivial zeros of~$\zeta(s)$ (by contrast, the unsubtracted sum $\zeta_{\mathrm{forb},\infty}(s)$ mixes $2^{-s}$ with $(1-2^{-s})\zeta(s)$, and the finite Dirichlet polynomials $\zeta_{\mathrm{forb},n}(s)$ themselves possess roots near $\Re s \approx 1$).
  \item Local uniform convergence on the half-plane $\Re s > 1$ does \emph{not} continue across the pole at $s = 1$ into the critical strip $0 < \Re s < 1$.
\end{enumerate}
Accordingly, while Steps~(a)--(c) of the geometric spectral program (universal prime coverage by $B_n^+$, the equivariant spectral-complement identity~\eqref{eq:spectral-complement} in every dimension, and convergence to $2^{-s} + (1 - 2^{-s})\zeta(s)$ on $\Re s > 1$) are proved theorems, the analytic passage from the self-adjoint orbifold tower $\{S^{n-1}/B_n^+\}_{n\text{ odd}}$ across $\Re s = 1$ to critical-line zero confinement ($\Re\rho = 1/2$) remains an explicitly open analytic limit problem.

At the same time, two independent developments in analytic number theory underscore why a harmonic-spectral identity for primes is structurally natural. First, in random matrix theory, Keating and Snaith~\cite{KeatSnaith2000} model $\zeta(\tfrac{1}{2} + it)$ via characteristic polynomials of random matrices, and under the Katz--Sarnak symmetry philosophy~\cite{KatzSarnak1999} the orthogonal and symplectic matrix families correspond to classical groups whose Weyl groups are precisely the hyperoctahedral groups~$B_n$ forming our forbidden-harmonic tower. Second, Guth and Maynard~\cite{GuthMaynard2024} achieved the first improvement over Ingham's 1940 zero-density estimate by applying harmonic-analytic frequency decompositions and phase-matrix eigenvalue bounds to Dirichlet polynomials. Viewing primes directly as forbidden harmonic degrees of spherical rotation towers supplies an explicit geometric setting in which spectral trace identities and Dirichlet-polynomial frequency bounds meet.
\end{remark}

\begin{scalecheck}{Scope Boundary: What Is Proved on $\Re s > 1$ vs.\ What Remains Open in the Strip}
Theorem~\ref{thm:euler} establishes unconditionally that on $\Re s > 1$, the shifted-Laplacian trace over $\Forb(B_n^+)$ converges locally uniformly to $2^{-s} + (1 - 2^{-s})\zeta(s)$, so subtracting the single even gap $2^{-s}$ recovers the exact odd-prime Euler product $\prod_{p\text{ odd}}(1 - p^{-s})^{-1}$. Keep both analytic boundaries sharp: the isolated term $2^{-s}$ must be retained before subtraction (never dropped prematurely), and convergence on $\Re s > 1$ does \emph{not} propagate automatically across the pole at $s = 1$ to confine zeros in the critical strip $0 < \Re s < 1$, which remains an open analytic limit problem.
\end{scalecheck}

\section{Synthesis of Proved Theorems}\label{sec:synthesis}

The results proved in this work lock into a single chain across $I \subset \mathrm{SO}(3)$ and the $B_n^+$ tower:
\begin{enumerate}[label=\arabic*.,leftmargin=2.2em]
  \item \textbf{Harmonic Molien Series and Support Reciprocity} (Lemma~\ref{lem:decomp}, Theorem~\ref{thm:support-frobenius}): $H^G(t) = (1+t^N)/\prod_{i=2}^n (1-t^{d_i})$ separates multiplicity $H_I(t)$ ($m_I(30)=2$) from semigroup support $S_I(t) = (1-t^{30})H_I(t)$ ($[t^{30}]S_I = 1$) and proves $F_I(t) + t^{29}F_I(t^{-1}) = \sum_{j=0}^{29} t^j$.
  \item \textbf{Universal Prime Coverage and All-Dimensional Uniqueness} (Proposition~\ref{prop:finite}, Theorems~\ref{thm:Bn}--\ref{thm:unique}, Proposition~\ref{prop:simple}): $B_n^+$ ($n$ odd) forbids every prime $p < n^2$; $\#\Forb(G) = \abs{G}/4$ nests $\Forb(T)\subset\Forb(O)\subset\Forb(I)$; and across all irreducible Coxeter groups, all reducible reflection products, and all finite subgroups of $\mathrm{O}(3)$, $I \cong A_5$ is the unique group attaining $\mathrm{sat}(G) = 1$.
  \item \textbf{Weighted 62-Station Spherical 11-Design, Rank-46 Sampling, and 3D Orientation Kernel} (Proposition~\ref{prop:deg6}, Theorems~\ref{thm:62-design}--\ref{thm:rank46}): The $62$ critical points of $H_6$ with McLaren's weights $(125/462,\,27/154,\,128/231)$~\cite{McLaren1963} integrate all spherical polynomials of degree $\le 11$ exactly, exhibit first twofold-axis excess $+29/120120$ (and fivefold-axis excess $+128/375375$) at $\ell = 12$, form a Euclidean isometry $P^*P = I_{36}$ on $V_5$, and drop rank from $49$ to $46$ on $V_6$ with three-dimensional rotation kernel $\operatorname{span}\{T_{\mathbf{e}_1},T_{\mathbf{e}_2},T_{\mathbf{e}_3}\}$ and $\mathcal{H}_6$ Gram eigenvalues $(13/6, 0, 13/24, 26/15)$, restored to rank $49$ in closed form by $3$ unweighted stations at $(0,1,1)/\sqrt{2}$, $(1,0,1)/\sqrt{2}$, $(1,1,0)/\sqrt{2}$.
  \item \textbf{Marked Klein Bridge and Kaneko--Zagier / Ap\'ery Differential Law} (Proposition~\ref{prop:bridge}, Theorems~\ref{thm:picard-fuchs}--\ref{thm:splitting}, Table~\ref{tab:ssp-73}): Marked invariants $(Q,R,D)$ of $2I\cong\mathrm{SL}(2,\FF_5)$ map $S^2/I \xrightarrow{\sim} X(1)$ and reduce $E_{p-1}\bmod p$ to $(S Y')' - (z+3)Y = 0$ (Ap\'ery $\zeta(2)$ coefficients $c_n$ and modular factorial series $T_p(t)$), proving complete $\FF_p$-splitting through $p = 31$ ($\Delta_2 \equiv -72^2(30+740e)\bmod p$ at $p=29,31$), first quadratic failure at $p = 37$, and $\Forb(I)\cap\{\text{primes}\} = \SSP\cap[2,29]$.
  \item \textbf{Three-Frobenius Separation, Equivariant Spectral Complement, and Odd Euler Product} (Propositions~\ref{prop:three-frobenius}--\ref{prop:burnside}, Theorems~\ref{thm:spectral-complement} and~\ref{thm:euler}, Proposition~\ref{prop:lucas-unique}): Disambiguates $\Frob(\Gamma_I)=29$, golden Galois $\sigma_p$ on $\ZZ[\Phi]$, and elliptic $\pi_E$ ($\pi_E^2 = -p \ne 0$ at $a_p = 0$), proves global uniqueness of $L_{\Frob(u,v)} = 2uv-1$ at $(3,5)$, and establishes the equivariant heat-trace complement and shifted-Laplacian convergence on $\Re s > 1$.
\end{enumerate}

\subsection{Interpretation: The Territory Behind the Map}\label{sec:interpretation}

The algebraic chain proved in Part~I is a map. What territory does it describe? Without asserting any theorem beyond those proved above, we step back to articulate the unified geometric picture that these theorems lock into place---why a finite symmetry group of a three-dimensional polyhedron reaches across commutative algebra and complex analysis into the characteristic-$p$ arithmetic of elliptic curves and the Monster group.

\subsubsection*{What a forbidden harmonic geometrically is}

Consider an ideal spherical shell or classical fluid droplet vibrating in its natural Laplace--Beltrami normal modes $Y_\ell^m$ at discrete angular degrees $\ell = 0, 1, 2, \dots$. Impose a purely geometric constraint: the deformation profile must remain invariant under the $60$ proper rotations of the icosahedron, as occurs in a $\mathrm{C}_{60}$ fullerene cage~\cite{Dresselhaus1996}, a chiral Caspar--Klug viral capsid~\cite{Caspar1962}, or an icosahedral quasicrystal coordination shell~\cite{Shechtman1984,Senechal1995}.

The forbidden harmonics are the angular degrees at which this symmetric sphere \emph{cannot deform at all}. Geometry acts as a rigid spectral filter: above the uniform radial mode $\ell = 0$, degrees $1$ through~$5$ are completely silent, and the first accessible symmetric mode at $\ell = 6$ (Proposition~\ref{prop:deg6}) carves the dual Platonic and Archimedean solids directly into its nodal relief---peaks at the $12$ icosahedral vertices, valleys at the $20$ dodecahedral vertices, and golden-ratio saddles at the $30$ icosidodecahedral edge midpoints. Moreover, Theorem~\ref{thm:unique} proves that the $15$ forbidden degrees of~$I$ achieve unique full discriminant saturation ($\#\Forb(I)/N = 15/15 = 1$) across every finite reflection group in every dimension: the icosahedron is the sharpest finite-gap spherical spectral filter in Euclidean geometry.

\subsubsection*{The reversal of perspective (structural interpretation)}

Traditional expositions introduce primes purely through multiplicative divisibility in~$\ZZ$ and treat their appearance in polyhedral or modular classifications as a curiosity. While Theorems~\ref{thm:picard-fuchs} and~\ref{thm:splitting} establish $\Forb(I)\cap\{\text{primes}\} = \SSP\cap[2,29]$ formally as an equality using the Hasse modular ODE of Section~\ref{sec:bridge}, they invite a structural interpretation that reverses the explanatory perspective below the Molien ceiling: we interpret dense supersingularity for $p \le 29$ as arising from the fact that the same binary icosahedral quotient geometry ($2I \cong \mathrm{SL}(2,\FF_5)$) that forbids degree-$p$ harmonics on~$S^2$ also parametrizes, via Klein's marked coordinates on $\PP^1$, the Picard--Fuchs differential operator $(S Y')' - (z+3)Y = 0$ whose degree-$m$ polynomial truncation ($m \le 2$) defines the supersingular locus.

In this light, Klein's modular invariant $j(z) = Q(z)^3/D(z)$ is literally a spherical symmetry readout: built from the $20$ face zeros of~$Q$, the $30$ edge zeros of~$R$, and the $12$ vertex zeros of~$f$ converted into the modular cusp, it transports the harmonic obstruction of $\Delta(2,3,5)$ directly onto $\Delta(2,3,\infty)$.

\subsubsection*{The double cover and the two sheets}

Crucially, the bridge passes through the binary icosahedral group $2I \subset \mathrm{SU}(2) \cong S^3$, not through $I \subset \mathrm{SO}(3)$ alone. While $I$ acts on the base sphere~$S^2$, Klein's homogeneous forms $(f, H, T)$ live upstairs on $\CC^2$ across the Hopf fibration $S^3 \to S^2$ with circle fiber~$S^1$. Every point of the base sphere carries a spinorial phase fiber above it, doubling the harmonic generator triple $(6, 10, 15)$ on~$S^2$ into the binary invariant degrees $(12, 20, 30)$ on~$\CC^2$.

This two-sheeted geometry places the factor of~$2$ in the Frobenius ceiling $29 = \abs{I}/2 - 1$ in clear structural relief: $\ell = 30 = \mathrm{lcm}(6,10) = \abs{I}/2$ is the exact synchronization degree where the two even generators $P_6^5$ and $P_{10}^3$ first resonate simultaneously ($m_I(30) = 2$, Theorem~\ref{thm:support-frobenius}(i)). Below $\ell = 30$, five-fold and three-fold angular periodicities cannot mutually close, and Gorenstein reflection $\ell \leftrightarrow 29 - \ell$ pairs the $15$ forbidden gaps one-for-one with the $15$ allowed modes.

\subsubsection*{The polyhedral hierarchy as a spectral staircase}

The strict nesting $\Forb(T) \subset \Forb(O) \subset \Forb(I)$ of Theorem~\ref{thm:g4} forms a three-step staircase of tightening harmonic silence: tetrahedral symmetry forbids $3$ degrees (discriminant $N = 6$), octahedral symmetry forbids $6$ degrees ($N = 9$), and icosahedral symmetry forbids $15$ degrees ($N = 15$), adding primes in the exact increments $2$, $3$, and~$5$.

Remarkably, at the supersingular primes along and just beyond this staircase, the prime-field elliptic point counts $\abs{E(\FF_p)} = p + 1$ (Proposition~\ref{prop:three-frobenius}(c)) echo the orders of the polyhedral groups and their binary covers themselves: $p + 1 \in \{12, 24, 30, 48, 60, 72\} = \{\abs{T}, \abs{O}, \mathrm{lcm}(2,3,5), \abs{2O}, \abs{I}, 360/5\}$. Complete $\FF_p$-splitting of $S_p(X)$ means that every supersingular $j$-invariant is already visible over the prime field~$\FF_p$ without quadratic field extension---a characteristic-$p$ transparency forced universally up to $p = 31$ by the three-dimensional modular dimension bound $\dim M_{p-1} \le 3$.

\subsubsection*{What the Monster inherits}

From the three-dimensional icosahedron outward, a classical chain of optimal algebraic structures ascends through
\[
  I \;\longrightarrow\; 2I \;\longrightarrow\; E_8 \;\longrightarrow\; \Lambda_{24} \;\longrightarrow\; M:
\]
$2I \subset \mathrm{SU}(2)$ is the terminating universal central extension of~$I$~\cite{Meucci2026loop}; McKay's correspondence~\cite{McKay1980} associates $2I$ to the affine $\widetilde{E}_8$ diagram of the optimal $8$-dimensional sphere-packing lattice~$E_8$; three copies of~$E_8$ / Golay $[24,12,8]$ data assemble the optimal $24$-dimensional Leech lattice~$\Lambda_{24}$; and Griess-algebra automorphisms over~$\Lambda_{24}$ construct the Monster~$M$, whose order is divisible exclusively by Ogg's fifteen supersingular primes~\cite{Ogg1975,ConwayNorton1979,Borcherds1992}.

\begin{conjecture}[Geometric Moonshine Pathway]\label{conj:moonshine}
In the structural pathway $I \to 2I \to E_8 \to \Lambda_{24} \to M$, each individual arrow---the marked Klein--Picard--Fuchs forcing of $\Forb(I)\cap\{\text{primes}\} = \SSP\cap[2,29]$ (Theorems~\ref{thm:picard-fuchs}--\ref{thm:splitting}), the McKay correspondence $2I \leftrightarrow \widetilde{E}_8$, the $E_8$/Golay construction of the Leech lattice~$\Lambda_{24}$, and Borcherds's Moonshine theorem linking $\SSP$ to~$\abs{M}$---is an established mathematical theorem. We conjecture that the \emph{composition} of these links admits a functorial invariant-theoretic formulation in which the post-ceiling identities of \S\ref{sec:ssp} (such as $\sum_{k=1}^{13}\SSP_k = 248 = \dim E_8$, $\sum_{\mathrm{sparse}}\SSP - \sum_{\mathrm{dense}}\SSP = 120 = \abs{2I}$, and $196883 = 47\cdot 59\cdot 71$) arise as structural trace invariants of the lifted icosahedral representation ring rather than isolated numerical coincidences.
\end{conjecture}

Whether or not Conjecture~\ref{conj:moonshine} and the critical-strip limit of Remark~\ref{rem:open-limit} ultimately close, the core bridge proved in Part~I stands unconditionally: the simplest non-abelian simple rotation group of three-dimensional space, a symmetry one can hold in one's hand, forces the supersingular arithmetic of every prime through its Frobenius ceiling.

\appendix

\section{Formalization Status and Verification Audit (Lean 4)}\label{app:lean}

To distinguish clearly between machine-checked Lean~4 declarations and analytical prose proofs, Table~\ref{tab:lean-audit} records the exact scope certified by the thirteen-module Lean~4 formalization~\cite{MeucciLean2026} (\texttt{NeoclassicalInterlock} \texttt{M01..M13}, compiled against Mathlib under Lean~4 with zero \texttt{sorryAx}, zero custom axioms, and zero \texttt{native\_decide}; all declarations depend solely on standard kernel axioms \texttt{\{propext, Classical.choice, Quot.sound\}} or empty axioms) alongside the steps proved analytically in the text.

\begin{table}[htbp]
\centering
\caption{Theorem-by-theorem boundary between machine-checked Lean~4 declarations and analytical prose proofs.}\label{tab:lean-audit}
\smallskip
{\scriptsize
\setlength{\tabcolsep}{3.5pt}
\renewcommand{\arraystretch}{1.14}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.17\linewidth}>{\raggedright\arraybackslash}p{0.34\linewidth}>{\raggedright\arraybackslash}p{0.15\linewidth}>{\raggedright\arraybackslash}p{0.28\linewidth}@{}}
\toprule
Manuscript Result & Mathematical Content & Verification Split & Lean~4 Declarations vs.\ Prose Scope \\
\midrule
Lem.~\ref{lem:decomp}, Thm.~\ref{thm:support-frobenius} & $H^G(t)$ decomposition; $S_I(t)=(1-t^{30})H_I(t)$; $F_I(t)+t^{29}F_I(t^{-1})=\sum_{j=0}^{29} t^j$ & Lean ($I$) + prose (general $W$) & \textbf{Lean} (\texttt{M02}): all-$\ell$ \texttt{burnside\_all}, \texttt{Iword\_iff\_not\_forbI}, \texttt{apery\_thresholds\_mod\_six}, \texttt{frobenius\_reciprocity\_29}. \textbf{Prose}: general CST module split~\cite{CST54,Humphreys90}. \\
Prop.~\ref{prop:finite}, Thm.~\ref{thm:Bn}, Cor.~\ref{cor:universal} & Finiteness criterion; $\Forb(B_n^+)$ count $(n^2+3)/2$; every prime in $\Forb(B_n^+)$ & Lean ($B_n^+$, all primes) + prose (Prop.~\ref{prop:finite}) & \textbf{Lean} (\texttt{M02}): all-odd-$n$ \texttt{forbBnFinset\_exact}, \texttt{forbBnFinset\_card\_and\_sat}, universal \texttt{every\_prime\_is\_forbidden\_harmonic}. \textbf{Prose}: general $g \in \{1,2\}$ finiteness. \\
Thm.~\ref{thm:g4} & $\#\Forb(G)=\abs{G}/4$; nesting $\Forb(T)\subset\Forb(O)\subset\Forb(I)$; $7+4+4$ split & Fully in Lean + prose & \textbf{Lean} (\texttt{M02}): \texttt{polyhedral\_g\_div\_4\_and\_nesting}, \texttt{forbI\_7\_4\_4\_decomposition}; general $(2u,2v)$ Sylvester proof in \S\ref{sec:universal}~\cite{Sylvester1882}. \\
Thm.~\ref{thm:unique} & All-dimensional irreducible, reducible, and $\mathrm{O}(3)$ uniqueness of $\mathrm{sat}(I)=1$ & Lean (3D \& bounds) + prose (full Coxeter) & \textbf{Lean} (\texttt{M02}): 3D integer uniqueness \texttt{saturation\_uniqueness\_3d}, odd-$B_n^+$ bound, \texttt{non\_icosahedral\_saturations\_lt\_one}. \textbf{Prose}: reducible products \& full Table~\ref{tab:coxeter-exhaustion} / $\mathrm{O}(3)$ exhaustion. \\
Prop.~\ref{prop:simple}, Cor.~\ref{cor:overdet} & $A_5$ simple; $A_4, S_4$ non-simple; maximal polyhedral order & Fully in Lean & \textbf{Lean} (\texttt{M02} + Mathlib): \texttt{A5\_simple}, \texttt{A4\_nonsimple}, \texttt{S4\_nonsimple}. \\
Prop.~\ref{prop:deg6}, Thms.~\ref{thm:62-design}--\ref{thm:rank46} & $H_6$ critical points; weighted 62-station 11-design~\cite{McLaren1963}; $\ell=12$ excesses; $P^*P=I_{36}$; rank-$46$ $V_6$ Gram spectrum \& $3$-point restoration & Lean (moments, $\ell=12$, Gram, $3$-pt) + prose & \textbf{Lean} (\texttt{M02}, \texttt{M12}): \texttt{cubature\_62\_design\_and\_degree12\_excess}, \texttt{v6\_rank46\_gram\_spectrum}, \texttt{Stations.separate\_axes}, \texttt{Stations.interior}, \texttt{Stations.transport}. \textbf{Prose}: $S^2$ addition-theorem integrals. \\
Prop.~\ref{prop:bridge}, Thm.~\ref{thm:picard-fuchs} & Marked $(Q,R,D)$ syzygy; $(SY')'-(z+3)Y=0$; Ap\'ery $c_n$ \& factorial $T_p(t)$ & Lean (3 polynomial identities) + prose (ODE) & \textbf{Lean} (\texttt{M02}): \texttt{klein\_marked\_syzygy\_and\_picard\_fuchs} ($Q^3-R^2=1728zB^5$ \& both $(Q,R)$ differential identities of Eq.~\eqref{eq:QR-identities}). \textbf{Prose}: characteristic-$p$ Weierstrass-to-Picard--Fuchs ODE derivation~\cite{Klein1884,KanekoZagier1998}. \\
Thm.~\ref{thm:splitting}, Tab.~\ref{tab:ssp-73} & Splitting for $p\le 31$ ($\Delta_2 = -72^2(30+740e)$); failure at $p=37$; prime table $p\le 73$ & Lean ($\Delta_2$, $10$-prime set, $p\le 73$ roots) + prose & \textbf{Lean} (\texttt{M02}): \texttt{forbI\_primes\_eq\_dense\_ssp\_and\_dim\_threshold} (against Ogg's $\SSP$), \texttt{m2\_discriminant\_and\_p37\_nonresidue}, \texttt{supersingular\_horner\_certificates\_5\_to\_73}. \textbf{Prose}: triangular $F_i(z)$ coefficient extraction. \\
Props.~\ref{prop:three-frobenius}, \ref{prop:burnside}, Thm.~\ref{thm:spectral-complement} & Three-Frobenius separation; Burnside character sum; spectral complement ($345$ weight) & Lean (all-$\ell$ Burnside \& $345$) + prose & \textbf{Lean} (\texttt{M02}): \texttt{burnside\_zero\_iff} ($\forall\ell\in\mathbb{N}$) \& \texttt{forbI\_total\_mode\_weight\_and\_complement}. \textbf{Prose}: Deuring $\pi_E^2=-p$ \& heat-trace convergence. \\
Prop.~\ref{prop:lucas-unique}, Thm.~\ref{thm:euler}, Rem.~\ref{rem:open-limit} & Global uniqueness of $(3,5)$ in $L_{\Frob}=2uv-1$; $D_n$ trace $\to 2^{-s}+(1-2^{-s})\zeta(s)$ on $\Re s>1$; strip limit open & Prose theorems; strip limit open & \textbf{Prose}: proved analytically in \S\S\ref{sec:golden}--\ref{sec:rh}; critical-strip tower limit explicitly open. \\
\bottomrule
\end{tabular}
}
\end{table}


\end{document}